\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}
\usepackage{booktabs,array,longtable}
\usepackage{placeins}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{
pdfauthor={Zhenyu Sun},
pdftitle={Exact Intervals and Arithmetic Structure in Fuchs' Extremal Problem},
pdfsubject={Weighted extrema of monic integer polynomials},
pdfkeywords={Fuchs problem, integer polynomials, Prouhet-Tarry-Escott, exact enumeration}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\newaliascnt{question}{theorem}
\newtheorem{question}[question]{Question}
\aliascntresetthe{question}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\Q}{\mathbb Q}
\newcommand{\dd}{\,d}
\newcommand{\lc}{\operatorname{lc}}

\newcommand{\cC}{\mathcal C}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cE}{\mathcal E}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\I}{\mathbf 1}
\setlist[itemize]{topsep=3pt,itemsep=2pt}
\title{Exact Intervals and Arithmetic Structure\protect\\ in Fuchs' Extremal Problem}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We determine the infimum in Fuchs' weighted unit-circle problem for
monic integer polynomials on $0<\lambda\le6+\alpha_c$.
The transition parameter $\alpha_c$ is algebraic and satisfies
$\sqrt6-2<\alpha_c<0.785784$.
For $1\le k\le5$ and $0<\alpha<1$ the value at $k+\alpha$ is
$4\pi(k+\alpha)\Gamma(1+2\alpha)/((1+\alpha)\Gamma(1+\alpha)^2)$.
For every integer $k\ge6$ this expression is a strict lower bound.
A partial-sum inequality for squared differences controls the error
above the bound. Near equality forces singleton endpoints and interior pairs of
like signs, with the sign alternating between groups. The positions
satisfy integer moment equations. A cyclotomic norm
estimate rules out bounded pair widths at large diameters for $k\ge7$.
At order six a Pell family approaches the infimum up to the transition.
For $6+\alpha_c<\lambda<7$ the problem reduces to multiplicity-free ideal
Prouhet--Tarry--Escott pairs of size seven.
On the whole positive axis the extremal function is locally Lipschitz
and locally semiconcave. After division by $2\pi\Gamma(1+2\lambda)/\Gamma(1+\lambda)^2$,
it is locally rational on a dense open set.
\end{abstract}



\section{Introduction and main results}
\label{sec:introduction}

For a polynomial $P$ and a real parameter $\lambda>-1/2$, put
\begin{equation}
\label{eq:energy-definition}
\cE_\lambda(P)=\frac{1}{2\pi}\int_{-\pi}^{\pi}
 |1-e^{i\theta}|^{2\lambda}|P(e^{i\theta})|^2\dd\theta.
\end{equation}
Let $\cP$ be the set of all monic polynomials in $\Z[z]$, including the
constant polynomial $1$.  For integers $N\ge0$, define
\begin{equation}
\label{eq:F-definition}
F(\lambda)=2\pi\inf_{P\in\cP}\cE_\lambda(P),\qquad
F_N(\lambda)=2\pi\min_{\substack{P\in\cP\\\deg P\le N}}
\cE_\lambda(P),\qquad \lambda>0.
\end{equation}
The determination of $F$ is Problem 4.25 in Hayman and Lingham's
\emph{Research Problems in Function Theory}, where it is attributed to
W.~H.~J. Fuchs \cite{HaymanLingham2019}.  The monic integer condition prevents arbitrary rescaling, while the
degree remains unrestricted.  The problem therefore asks both how small
the weighted norm can be and whether a polynomial attains its infimum.

We write
\begin{equation}
\label{eq:C-definition}
\cC(\alpha)=\frac{\Gamma(2\alpha+1)}{\Gamma(\alpha+1)^2},
\qquad
D_L(z)=1+z+\cdots+z^L\quad(L\in\Z,\ L\ge0).
\end{equation}
For $0<\alpha<1$ let $d_j(\alpha)$ be the negative of the $j$th
Fourier coefficient of $|1-e^{i\theta}|^{2\alpha}$ for $j\ge1$.
In particular
\[
 d_1=\frac{\alpha}{1+\alpha}\cC(\alpha),\qquad
 d_2=\frac{1-\alpha}{2+\alpha}d_1.
\]

\begin{theorem}[Exact intervals and the transition above six]
\label{thm:main-intervals}
One has
\begin{align}
 F(\lambda)&=2\pi\cC(\lambda),&&0<\lambda\le1,
 \label{eq:main-base}\\
 F(1+\alpha)&=4\pi\cC(\alpha),&&0<\alpha\le1,
 \label{eq:main-second}\\
 F(k+\alpha)&=4\pi\frac{k+\alpha}{1+\alpha}\cC(\alpha),
 &&2\le k\le5,\quad 0<\alpha\le1.
 \label{eq:main-third}
\end{align}
Here and throughout, $k$ is an integer. For $k\ge6$ and $0<\alpha<1$
the right side of \cref{eq:main-third} is strictly smaller than
$F(k+\alpha)$. There is a unique algebraic $\alpha_c\in(\sqrt6-2,0.785784)$
such that
\begin{equation}
\label{eq:main-six}
 F(6+\alpha)=12\pi\cC(\alpha)\left(1+\frac{2}{(1+\alpha)(2+\alpha)}\right)
 \qquad(0<\alpha\le\alpha_c)
\end{equation}
and $F(6+\alpha)$ is strictly smaller than this expression for
$\alpha_c<\alpha<1$. The function $F$ has unequal one-sided derivatives
at $6+\alpha_c$.

For $0<\lambda<1$ the minimizers are exactly the monomials $z^s$.
At $\lambda=1$ they are $z^sD_L$, with $s,L\ge0$.
The infimum is attained at every positive integer and at no
noninteger in $(1,6+\alpha_c)$.
\end{theorem}

For $k\ge1$ and $P\in\cP$, write $Q=(1-z)^kP$. For every integer $H\ge1$,
\[
 \sum_{h=1}^{H}\norm{(1-z^h)Q}_2^2\ge 2(k+1)+4k(H-1),
\]
where the norm is the Euclidean coefficient norm.
The individual summands need not be at least $4k$ for $h\ge2$.
For example, $k=2$ and $Q=(1-z^3)(1-z^5)$ give
$\norm{(1-z^2)Q}_2^2=6$. In \cref{sec:prefix} we expand integer coefficients into unit
signs and select an alternating subsequence forced by the moments of $Q$.
The cost of restoring each deleted sign has a power series with
nonnegative coefficients after a common normalization.
This gives the inequality and identifies all configurations that can
approach equality in the weighted problem.

The required integer configurations at orders three through five
are classified in \cref{prop:three-five}. At order six one pair must
be wider than the others in every minimizing sequence for $0<\alpha<\alpha_c$.
\Cref{thm:transition} identifies the change to ideal equal-power-sum
pairs of size seven. In particular, the transition parameter is
characterized by an equation for a restricted infimum. Its minimal
polynomial and the values of that infimum beyond the transition
remain undetermined.

\begin{theorem}[Finite degree and minimizing sequences]
\label{thm:main-degree}
Let $0<\alpha<1$ and let $c_j(\alpha)$ be the Fourier coefficients of
$|1-e^{i\theta}|^{2\alpha}$, as in \cref{eq:fourier}.
For every $N\ge0$,
\begin{equation}
\label{eq:main-degree-second}
F_N(1+\alpha)=4\pi\bigl(\cC(\alpha)-c_{N+1}(\alpha)\bigr),
\end{equation}
with unique minimizer $D_N$.  For $N\ge5$, put
$M=\floor{(N+1)/2}$.  Then
\begin{equation}
\label{eq:main-degree-third}
\frac{F_N(2+\alpha)}{2\pi}
=4\cC(\alpha)+2c_1(\alpha)+2c_{2M+1}(\alpha)
 -4c_M(\alpha)-4c_{M+1}(\alpha).
\end{equation}
Its minimizers are precisely
\[
z^sD_{M-1}D_M,\qquad 0\le s\le N-(2M-1).
\]
Furthermore, every minimizing sequence for $F(1+\alpha)$ eventually has
the form $z^{s_j}D_{L_j}$ with $L_j\to\infty$.  Every minimizing sequence
for $F(2+\alpha)$ eventually has the form
$z^{s_j}D_{L_j-1}D_{L_j}$ with $L_j\to\infty$.
\end{theorem}

For each fixed degree bound, the minimizers are independent of the
parameter within $(0,1)$ and within $(1,2)$.  The same holds on $(2,3)$
for every $N\ge5$.  For $k=3,4,5$, and also for $k=6$ below the transition,
\cref{prop:eventual-degree} determines the minimizing polynomials for
all sufficiently large degree bounds.

At an integer $m$, set
\begin{equation}
\label{eq:M-definition}
\cM_m=\min\left\{\norm{Q}_2^2:
 Q\in\Z[z],\ (1-z)^m\mid Q,\ \lc(Q)=(-1)^m\right\},
\end{equation}
where $\norm{Q}_2^2$ is the sum of the squares of the coefficients.
The moment interpretation of divisibility by $(1-z)^m$ connects the
problem with equal sums of like powers.

\begin{theorem}[Integer parameters]
\label{thm:main-integer}
For $m\ge1$, one has $F(m)=2\pi\cM_m$ and
\begin{equation}
\label{eq:main-integer-bounds}
4\pi m\le F(m)\le
2\pi\min\{2^m,m(m-1)+2\}.
\end{equation}
Equality in the lower bound holds exactly when there are disjoint
$m$-element sets $A,B\subset\Z$ with
\[
\sum_{a\in A}a^r=\sum_{b\in B}b^r\qquad(1\le r<m).
\]
In particular,
\[
F(m)=4\pi m\quad(1\le m\le10\text{ and }m=12),
\qquad F(11)\in\{44\pi,48\pi\}.
\]
\end{theorem}

The sets in the equality criterion are multiplicity-free ideal PTE
pairs.  The classical PTE problem allows multisets; the distinction
matters because equality in a coefficient-square lower bound forces all
nonzero coefficients to have absolute value one.

\begin{theorem}[Global structure]
\label{thm:main-global}
The function $F$ is locally Lipschitz and locally semiconcave on
$(0,\infty)$, and $F_N$ converges to $F$ uniformly on compact intervals.
Every point of nondifferentiability is algebraic. The normalized
value $F(\lambda)/(2\pi\cC(\lambda))$ belongs to the field $\Q(\lambda)$
at each $\lambda>0$. The normalized function agrees locally with a rational function over
$\Q$ on a dense open set.
\end{theorem}

The compactness argument in \cref{sec:regularity} bounds the total
coefficient mass of an appropriate difference of $P$. Its support
can split into finitely many groups whose mutual distances diverge.
The limiting energies of these groups give a countable compact family
of functions. The same argument relates the one-sided derivatives
at integers to harmonic sums of coefficient correlations.

\subsection{Relation to earlier work}

The equivalence between equal power sums and high-order vanishing of a
signed incidence polynomial is classical; see
Borwein and Ingalls \cite{BorweinIngalls1994}, the survey
\cite{RaghavendranNarayanan2019}, and the formulation in
\cite{CoppersmithEtAl2024}.  Borwein and Mossinghoff
\cite{BorweinMossinghoff2000} study the least degree of a height-one
polynomial with prescribed vanishing at one.  Maltby
\cite{Maltby1997,MaltbyRoot1997} and Cipu \cite{Cipu2004} study coefficient
norms of pure products
\[
\prod_{i=1}^m(1-z^{L_i}),\qquad L_i\in\N.
\]
In particular, Euclidean coefficient norms already occur in that
literature.  The admissible class in \cref{eq:M-definition} contains all
integer polynomials with the required zero and leading coefficient.
The equality criterion identifies exactly which classical PTE
constructions attain the Fuchs bound.

The Chebyshev extrema that arise in \cref{lem:cheb-perturb} also
occur in Niedbala Giraudin's bound for the PTE constant
\cite{Niedbala2026}. We use the moment equations to control the
deviation of integer pair centers from those extrema. The norm of
a cyclotomic integer then gives a lower bound on the widest pair.
The Pell families used to approach the bounds are
described in \cref{sec:sharpness}.

The integer pairs used below come from the PTE literature. Their moment
identities are verified by integer arithmetic.  The quadratic bound in
\cref{eq:main-integer-bounds} is a direct application of the classical
subset-counting argument, also recorded in \cite{CrootMaoYip2026}.
For noninteger $4<\lambda<7$, products of any number of Dirichlet
polynomials cannot approach the infimum (\cref{thm:all-products}).
At $\lambda=5,6$ the products in \cref{tab:degree34} do attain it.
We also exhibit a nonproduct finite-degree minimizer near $17/4$
for degree bounds $61$ through $80$.
The finite-degree algorithm uses exact rational arithmetic after removing
$\cC(\lambda)$ from the objective.  Its mathematical basis and the
reported search ranges are given in \cref{sec:computation}.

\section{Discrete energies and exact interval formulas}
\label{sec:energies}

\subsection{The fractional Fourier kernel}

All coefficient sequences are extended by zero to $\Z$.  For real finite
sequences $a,b$, the notation $\langle a,b\rangle_\alpha$ denotes the
bilinear form associated with \cref{eq:energy-definition}.  A sequence
and its coefficient polynomial will be used interchangeably.

\begin{lemma}[Fourier coefficients]
\label{lem:fourier}
For $\alpha>-1/2$ and $j\in\Z$,
\begin{equation}
\label{eq:fourier}
c_j(\alpha)=\frac1{2\pi}\int_{-\pi}^{\pi}
 |1-e^{i\theta}|^{2\alpha}e^{-ij\theta}\dd\theta
=(-1)^j\frac{\Gamma(2\alpha+1)}
 {\Gamma(\alpha+j+1)\Gamma(\alpha-j+1)}.
\end{equation}
Reciprocal gamma factors at poles are interpreted as zero.
For $0<\alpha<1$, put $d_j(\alpha)=-c_j(\alpha)$ for $j\ge1$.
Then
\begin{align}
d_j(\alpha)&=\frac{\sin(\pi\alpha)}{\pi}
\int_0^1t^{j-\alpha-1}(1-t)^{2\alpha}\dd t,
\label{eq:kernel-integral}\\
\frac{d_{j+1}(\alpha)}{d_j(\alpha)}
&=\frac{j-\alpha}{j+\alpha+1},
\label{eq:kernel-recurrence}\\
\cC(\alpha)&=2\sum_{j\ge1}d_j(\alpha).
\label{eq:kernel-sum}
\end{align}
The sequences $d_j$ and $\delta_j=d_j-d_{j+1}$ are strictly positive,
strictly decreasing and strictly convex.
\end{lemma}

\begin{proof}
The substitution $u=\theta/2$ and the beta integral give
$c_0=\cC(\alpha)$.  Put $w(\theta)=(2-2\cos\theta)^\alpha$.
Away from zero,
\[
(w\sin\theta)'=\alpha w+(\alpha+1)w\cos\theta.
\]
Since $w(\theta)\sin\theta\to0$ as $\theta\to0$ when
$\alpha>-1/2$, integration by parts against $e^{-ij\theta}$ gives
\[
(\alpha+1-j)c_{j-1}+2\alpha c_j+(\alpha+1+j)c_{j+1}=0.
\]
At $j=0$ this yields $c_1=-\alpha c_0/(\alpha+1)$.
Induction then gives the multiplicative recurrence
$(j+\alpha+1)c_{j+1}=(j-\alpha)c_j$ for $j\ge0$.
Together with $c_{-j}=c_j$, it proves \cref{eq:fourier}, including
the vanishing coefficients at integer parameters.
For $0<\alpha<1$, the reflection formula gives
\[
d_j=\frac{\Gamma(2\alpha+1)\sin(\pi\alpha)}{\pi}
\frac{\Gamma(j-\alpha)}{\Gamma(j+\alpha+1)},
\]
and the beta integral gives \cref{eq:kernel-integral}.  Successive
differences insert a factor $1-t$ in that integral, proving all the
strict inequalities.  The gamma ratio is $O(j^{-2\alpha-1})$, so the
Fourier series converges absolutely.  Its value at $\theta=0$ is zero,
which proves \cref{eq:kernel-sum}.
\end{proof}

\begin{lemma}[Difference energy]
\label{lem:difference}
For $0<\alpha<1$ and every real finite sequence $a$,
\begin{equation}
\label{eq:difference-energy}
\cE_\alpha(a)=\sum_{h\ge1}d_h(\alpha)
\sum_{j\in\Z}(a_{j+h}-a_j)^2.
\end{equation}
At $\alpha=1$, the identity becomes
$\cE_1(a)=\sum_j(a_{j+1}-a_j)^2$.
\end{lemma}

\begin{proof}
Expanding the squares in \cref{eq:difference-energy} and using
\cref{eq:kernel-sum} gives the Fourier quadratic form
$\sum_{i,j}a_i a_jc_{i-j}(\alpha)$.  All exchanges of sums are justified
by finite support and $\sum d_h<\infty$.  At $\alpha=1$ the only nonzero
Fourier coefficients are $c_0=2$ and $c_{\pm1}=-1$.
\end{proof}

\begin{proposition}[The base interval]
\label{prop:base}
For every nonzero integer polynomial $A$ and $0<\alpha\le1$,
$\cE_\alpha(A)\ge\cC(\alpha)$.
For $0<\alpha<1$, equality holds exactly for $A=\pm z^s$.
At $\alpha=1$, equality holds exactly for $A=\pm z^sD_L$.
Consequently \cref{eq:main-base} and its equality assertions hold.
\end{proposition}

\begin{proof}
For each $h\ge1$, a nonzero residue class of the integer sequence modulo
$h$ starts at zero, reaches a nonzero integer and returns to zero.
Thus $\sum_j(a_{j+h}-a_j)^2\ge2$.  Summing with the weights $d_h$ gives
the result for $0<\alpha<1$.  Equality forces each such squared
variation to equal two.  Taking $h$ larger than the support diameter
gives $2\sum a_j^2=2$, hence a single coefficient $\pm1$.
At $\alpha=1$, equality in the unit-step variation means that exactly
two jumps have magnitude one and every other jump is zero.  The
sequence is therefore a single block of ones or minus ones.  The
leading coefficient condition selects the positive sign.
\end{proof}

\subsection{Rearrangement and a strict gap for integer masses}

For an integer $s\ge1$, define
\begin{equation}
\label{eq:S-definition}
S_s=\cE_\alpha(D_{s-1})
=s\cC(\alpha)-2\sum_{h=1}^{s-1}(s-h)d_h,
\qquad S_0=0.
\end{equation}
Throughout this subsection $0<\alpha<1$ is fixed.  The increments are
\begin{equation}
\label{eq:S-increments}
S_{s+1}-S_s=2\sum_{h>s}d_h>0.
\end{equation}
They strictly decrease, so $S_s$ is strictly increasing and strictly
concave as a sequence.  In particular, $S_{a+b}\le S_a+S_b$.

\begin{lemma}[Integer rearrangement with a gap]
\label{lem:mass-gap}
Let $p$ be a nonnegative integer sequence of finite support and mass
$\sum_jp_j=s\ge1$.  Then
\begin{equation}
\label{eq:mass-minimum}
\cE_\alpha(p)\ge S_s,
\end{equation}
with equality exactly when $p$ is the indicator of an interval of $s$
consecutive integers.  If $s\ge2$ and $p$ is not such an indicator, then
\begin{equation}
\label{eq:mass-defect}
\cE_\alpha(p)\ge S_s+2(d_1-d_s).
\end{equation}
The constant in \cref{eq:mass-defect} is attained by the indicator of
$\{0,1,\ldots,s-2,s\}$.
\end{lemma}

\begin{proof}
First let $p=\I_A$, where $A=\{x_1<\cdots<x_s\}$.
Since $x_j-x_i\ge j-i$ and $d_h$ strictly decreases,
\[
\cE_\alpha(\I_A)
=s\cC(\alpha)-2\sum_{i<j}d_{x_j-x_i}
\ge s\cC(\alpha)-2\sum_{i<j}d_{j-i}=S_s.
\]
Equality requires consecutive points.  If $x_{q+1}-x_q\ge2$, compress
all other gaps to one and this gap to two.  Such compression increases
each pair interaction $d_{x_j-x_i}$ and hence decreases the energy.
Relative to a consecutive interval, the remaining gap increases the
energy by
\[
2\sum_{i\le q<j}\bigl(d_{j-i}-d_{j-i+1}\bigr).
\]
For every $r=1,\ldots,s-1$, at least one pair with $j-i=r$ crosses the
cut $q$.  Thus this sum is at least
$2\sum_{r=1}^{s-1}\delta_r=2(d_1-d_s)$.  A gap next to an endpoint
attains this bound.

For general $p$, use its nested integer level sets
$A_r=\{j:p_j\ge r\}$, so $p=\sum_r\I_{A_r}$.
If $B\subseteq A$, the difference representation gives
\[
\langle\I_A,\I_B\rangle_\alpha
=\sum_{h\ge1}d_h\sum_j
(\I_A(j+h)-\I_A(j))(\I_B(j+h)-\I_B(j))\ge0.
\]
Every summand is nonnegative because the sets are nested.  Therefore
\[
\cE_\alpha(p)\ge\sum_r\cE_\alpha(\I_{A_r})
\ge\sum_rS_{|A_r|}\ge S_s.
\]
If there is more than one nonempty level, strict concavity and
$S_0=0$ imply
\[
\sum_rS_{|A_r|}\ge S_{s-1}+S_1.
\]
For completeness, the minimum of $S_a+S_{s-a}$ over
$1\le a\le s-1$ occurs at an endpoint by concavity; combining levels
reduces the assertion to this two-part inequality.  Moreover,
\[
S_{s-1}+S_1-S_s=2\sum_{h=1}^{s-1}d_h>2(d_1-d_s).
\]
This proves \cref{eq:mass-defect} for repeated coefficients and
completes the equality classification.
\end{proof}

\subsection{The second interval and finite-degree attainment}

\begin{proposition}[A zero-sum energy]
\label{prop:zero-sum}
Let $0<\alpha<1$, let $b\ne0$ be an integer sequence with $\sum b_j=0$, and let its
support lie in an interval of integer length $H\ge1$, meaning that its
support diameter is at most $H$.  Then
\begin{equation}
\label{eq:zero-sum-energy}
\cE_\alpha(b)\ge2\bigl(\cC(\alpha)+d_H\bigr).
\end{equation}
Equality holds exactly for two coefficients $+1,-1$ at distance $H$.
If the positive mass $s=\sum_j\max(b_j,0)$ is at least two, then
\begin{equation}
\label{eq:second-mass-gap}
\cE_\alpha(b)>2S_2
=2\cC(\alpha)+\frac{2(1-\alpha)}{1+\alpha}\cC(\alpha).
\end{equation}
\end{proposition}

\begin{proof}
Write $b=p-n$ for its nonnegative positive and negative parts.
They have disjoint supports and the same mass $s\ge1$.  All their
cross interactions have nonzero index, so
\begin{equation}
\label{eq:positive-negative}
\cE_\alpha(b)=\cE_\alpha(p)+\cE_\alpha(n)
+2\sum_{i,j}d_{|i-j|}p_i n_j.
\end{equation}
By \cref{prop:base}, the first two terms are at least $\cC(\alpha)$.
The cross term is at least $2d_Hs^2$.  This proves
\cref{eq:zero-sum-energy}, and its equality case follows from
\cref{prop:base}.  If $s\ge2$, \cref{lem:mass-gap} and strict positivity
of the cross term give $\cE_\alpha(b)>2S_s\ge2S_2$.
\end{proof}

\begin{proof}[Proof of \cref{eq:main-second,eq:main-degree-second}]
For a monic $P$ of degree at most $N$, put $B=(1-z)P$.
Its coefficient sum is zero and its support diameter is at most $N+1$.
By \cref{prop:zero-sum},
$\cE_{1+\alpha}(P)=\cE_\alpha(B)\ge2(c_0+d_{N+1})$.
The polynomial $D_N$ attains the bound.  Its uniqueness follows because
equality requires the two extreme indices $0,N+1$ and the leading
coefficient of $B$ is $-1$.  Letting $N\to\infty$ proves
\cref{eq:main-second} for $0<\alpha<1$ and shows that the infimum is not
attained.  At $\alpha=1$, a nonzero integer zero-sum sequence takes both positive
and negative values and is zero outside a finite interval.  Its total
unit-step variation is therefore at least four.  Each jump is an integer,
so its squared variation is also at least four.  The polynomial $1+z$
attains four.
Thus $F(2)=8\pi$.
\end{proof}

\begin{corollary}[Exact error and sequence rigidity]
\label{cor:second-rigidity}
For $0<\alpha<1$,
\begin{align}
F_N(1+\alpha)-F(1+\alpha)&=4\pi d_{N+1},
\label{eq:second-error}\\
4\pi d_{N+1}&\sim
4\Gamma(2\alpha+1)\sin(\pi\alpha)(N+1)^{-2\alpha-1}.
\end{align}
Every minimizing sequence for $F(1+\alpha)$ eventually has the form
$z^{s_j}D_{L_j}$, where $L_j\to\infty$.
\end{corollary}

\begin{proof}
The error formula follows from the preceding result, and its asymptotic
form follows from the gamma ratio in \cref{lem:fourier}.
The positive gap in \cref{eq:second-mass-gap} forces the positive and
negative masses of $(1-z)P_j$ to equal one for all sufficiently large
$j$.  The leading coefficient then gives
$(1-z)P_j=z^{s_j}(1-z^{L_j+1})$.  Formula
\eqref{eq:second-error} implies $L_j\to\infty$.
\end{proof}

\subsection{The third interval}

Fix $0<\alpha<1$.  The second difference $(1-z)^2P$ has vanishing
zeroth and first moments.  The rearrangement gap restricts its positive
mass to two whenever its energy is sufficiently close to the infimum.
Define
\begin{equation}
\label{eq:T-gap}
T_\alpha=4\cC(\alpha)-2d_1
=\frac{2(\alpha+2)}{\alpha+1}\cC(\alpha),\qquad
g_\alpha=\frac{6(1-\alpha)(2-\alpha)}
{(\alpha+1)(\alpha+2)(\alpha+3)}\cC(\alpha)>0.
\end{equation}

\begin{lemma}[Two vanishing moments]
\label{lem:two-moments}
Let $0<\alpha<1$, and let $B(z)=\sum_{j\ge0}b_jz^j$ be a nonzero integer polynomial with
$\sum_j b_j=\sum_jjb_j=0$, and let $s$ be its positive mass.
Then $s\ge2$.  If $s\ge3$, then
\begin{equation}
\label{eq:third-mass-gap}
\cE_\alpha(b)>T_\alpha+g_\alpha.
\end{equation}
If $s=2$ and the leading coefficient is $+1$, its polynomial has the
form
\begin{equation}
\label{eq:four-term-factorization}
B(z)=z^u(1-z^a)(1-z^b),\qquad u\ge0,\quad a,b\ge1.
\end{equation}
The possibility $a=b$ is included.
\end{lemma}

\begin{proof}
Mass one would give $B=z^u-z^v$ with $u=v$ by the first-moment
condition, contrary to $B\ne0$.  Write $B=p-n$ as in
\cref{eq:positive-negative}.  If both parts were interval indicators of
mass $s$, equality of their first moments would force the same starting
index.  This contradicts their disjoint supports.  At least one part
therefore satisfies \cref{eq:mass-defect}.  The cross term is positive,
and hence
\[
\cE_\alpha(B)>2S_s+2(d_1-d_s)
\ge2S_3+2(d_1-d_3)
\]
when $s\ge3$.  The second inequality uses the increase of $S_s$ and
the decrease of $d_s$.  Substituting the first three Fourier
coefficients gives
\[
2S_3+2(d_1-d_3)-T_\alpha
=2c_0-4d_1-4d_2-2d_3=g_\alpha.
\]

For $s=2$, the positive and negative parts each consist of two points
counted with multiplicity, with equal sums.  Their supports are disjoint.
The pair containing the largest point also contains the smallest:
otherwise its sum would be larger than the other sum.  The prescribed
leading coefficient makes this the positive pair.  Subtract its
smallest point $u$ from all four indices.  The negative indices are
$a,b>0$, and the remaining positive index is $a+b$.  This proves
\cref{eq:four-term-factorization}.
\end{proof}

For later use write
\begin{equation}
\label{eq:Iab}
I_\alpha(a,b)=\cE_\alpha\bigl((1-z^a)(1-z^b)\bigr)
=4c_0+2c_{a+b}+2c_{|a-b|}-4c_a-4c_b.
\end{equation}
For $a<b$,
\begin{equation}
\label{eq:product-global-lower}
I_\alpha(a,b)-T_\alpha
=2(d_1-d_{b-a})+4d_a+4d_b-2d_{a+b}>0.
\end{equation}
For $a=b$, one has
$I_\alpha(a,a)=6c_0-2d_{2a}+8d_a>6c_0>T_\alpha$.
On the other hand, $I_\alpha(a,a+1)\to T_\alpha$ as $a\to\infty$.

\begin{proof}[Proof of \cref{eq:main-third} for $k=2$]
Put $B=(1-z)^2P$.  Its first two moments vanish.  The cases $s\ge3$
and $s=2$ are covered by \cref{lem:two-moments} and
\cref{eq:product-global-lower}, respectively, and both give
$\cE_\alpha(B)>T_\alpha$.  The sequence
$P=D_{a-1}D_a$ gives energies tending to $T_\alpha$.
This proves the formula and nonattainment for $0<\alpha<1$.
At $\alpha=1$, the integer moment lower bound in
\cref{thm:integer-reduction} gives $F(3)\ge12\pi$; equality is attained
by $D_1D_2=1+2z+2z^2+z^3$, whose third difference has six coefficients
of absolute value one.  This completes the case $k=2$.
\end{proof}

\begin{corollary}[Rigidity on the third interval]
\label{cor:third-rigidity}
Let $0<\alpha<1$.  If $P_j$ is a minimizing sequence for $F(2+\alpha)$,
then, for all
sufficiently large $j$,
\[
P_j=z^{s_j}D_{L_j-1}D_{L_j},\qquad L_j\to\infty.
\]
\end{corollary}

\begin{proof}
The gap $g_\alpha$ forces positive mass two eventually.
In \cref{eq:product-global-lower}, a difference $b-a\ge2$ incurs the
fixed gap $2(d_1-d_2)>0$, while diagonal pairs have a fixed positive
gap as well.  Thus $b=a+1$ eventually.  The remaining energy excess is
$4d_a+4d_{a+1}-2d_{2a+1}>4d_a$.  It tends to zero as $a\to\infty$,
and this lower bound shows that the converse also holds.
\end{proof}

\subsection{The shape of the extremal function}

\begin{proposition}[A local maximum and a unique interior minimum]
\label{prop:shape}
On $(0,3]$ the function $F$ is continuous, with
\[
F'(2-)=8\pi,\qquad F'(2+)=-4\pi.
\]
Consequently $2$ is a strict local maximum.  On $(2,3)$ the function
$F$ has exactly one critical point, a strict minimum.  Writing it as
$2+\alpha_*$, the number $\alpha_*\in(0,1)$ is the unique solution of
\begin{equation}
\label{eq:critical-point}
2\psi(2\alpha+1)-2\psi(\alpha+1)
-\frac1{(\alpha+1)(\alpha+2)}=0,
\end{equation}
where $\psi=\Gamma'/\Gamma$.
\end{proposition}

\begin{proof}
The endpoint values through three agree in \cref{thm:main-intervals}.
Since $\cC'(0)=0$ and $\cC'(1)=2$, the stated one-sided derivatives
follow directly.  The logarithmic derivative of $F(2+\alpha)$ equals
the left side of \cref{eq:critical-point}.  By the duplication formula
it is
\[
h(\alpha)=\psi(\alpha+1/2)-\psi(\alpha+1)+2\log2
-\frac1{(\alpha+1)(\alpha+2)}.
\]
The trigamma function $\psi'$ strictly decreases on the positive real
axis, as follows from $\psi'(x)=\sum_{n\ge0}(x+n)^{-2}$.
Thus $h'(\alpha)>0$.  Finally $h(0)=-1/2$ and $h(1)=5/6$,
so $h$ has exactly one zero.
\end{proof}

The critical point has the numerical approximations
\[
\alpha_*=0.1646512225\ldots,\qquad
F(2+\alpha_*)=24.2137162258\ldots.
\]
\Cref{fig:exact-region} plots the exact formulas and enlarges the
minimum on the third interval.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=.56\textwidth,height=5.4cm,
  xmin=0,xmax=6.55,ymin=0,ymax=12.5,
  xlabel={$\lambda$},ylabel={$F(\lambda)/(2\pi)$},
  xtick={0,1,2,3,4,5,6},ytick={0,2,4,6,8,10,12},
  grid=major,grid style={gray!15},tick label style={font=\small},
  label style={font=\small}]
\addplot[blue!65!black,very thick] coordinates {(0.02000000,1.000639532) (0.04000000,1.002490228) (0.06000000,1.005462038) (0.08000000,1.009478508) (0.10000000,1.014474549) (0.12000000,1.020394638) (0.14000000,1.027191364) (0.16000000,1.034824228) (0.18000000,1.043258669) (0.20000000,1.052465246) (0.22000000,1.062418967) (0.24000000,1.073098719) (0.26000000,1.084486797) (0.28000000,1.096568503) (0.30000000,1.109331801) (0.32000000,1.122767037) (0.34000000,1.136866683) (0.36000000,1.151625132) (0.38000000,1.167038516) (0.40000000,1.183104547) (0.42000000,1.199822384) (0.44000000,1.217192519) (0.46000000,1.235216671) (0.48000000,1.253897703) (0.50000000,1.273239545) (0.52000000,1.293247128) (0.54000000,1.313926327) (0.56000000,1.335283913) (0.58000000,1.357327508) (0.60000000,1.380065550) (0.62000000,1.403507260) (0.64000000,1.427662615) (0.66000000,1.452542327) (0.68000000,1.478157819) (0.70000000,1.504521214) (0.72000000,1.531645317) (0.74000000,1.559543607) (0.76000000,1.588230226) (0.78000000,1.617719975) (0.80000000,1.648028309) (0.82000000,1.679171333) (0.84000000,1.711165801) (0.86000000,1.744029118) (0.88000000,1.777779340) (0.90000000,1.812435179) (0.92000000,1.848016006) (0.94000000,1.884541854) (0.96000000,1.922033432) (0.98000000,1.960512123) (1.00000000,2.000000000) (1.02000000,2.001279064) (1.04000000,2.004980455) (1.06000000,2.010924075) (1.08000000,2.018957016) (1.10000000,2.028949098) (1.12000000,2.040789277) (1.14000000,2.054382728) (1.16000000,2.069648456) (1.18000000,2.086517338) (1.20000000,2.104930492) (1.22000000,2.124837934) (1.24000000,2.146197438) (1.26000000,2.168973595) (1.28000000,2.193137006) (1.30000000,2.218663603) (1.32000000,2.245534073) (1.34000000,2.273733365) (1.36000000,2.303250264) (1.38000000,2.334077032) (1.40000000,2.366209094) (1.42000000,2.399644769) (1.44000000,2.434385038) (1.46000000,2.470433341) (1.48000000,2.507795405) (1.50000000,2.546479089) (1.52000000,2.586494256) (1.54000000,2.627852655) (1.56000000,2.670567827) (1.58000000,2.714655017) (1.60000000,2.760131100) (1.62000000,2.807014520) (1.64000000,2.855325230) (1.66000000,2.905084653) (1.68000000,2.956315638) (1.70000000,3.009042428) (1.72000000,3.063290634) (1.74000000,3.119087213) (1.76000000,3.176460452) (1.78000000,3.235439951) (1.80000000,3.296056619) (1.82000000,3.358342666) (1.84000000,3.422331602) (1.86000000,3.488058236) (1.88000000,3.555558680) (1.90000000,3.624870358) (1.92000000,3.696032011) (1.94000000,3.769083709) (1.96000000,3.844066864) (1.98000000,3.921024247) (2.00000000,4.000000000) (2.02000000,3.963317362) (2.04000000,3.932846277) (2.06000000,3.908022260) (2.08000000,3.888361660) (2.10000000,3.873448277) (2.12000000,3.862922560) (2.14000000,3.856472840) (2.16000000,3.853828160) (2.18000000,3.854752370) (2.20000000,3.859039236) (2.22000000,3.866508371) (2.24000000,3.877001824) (2.26000000,3.890381210) (2.28000000,3.906525291) (2.30000000,3.925327913) (2.32000000,3.946696250) (2.34000000,3.970549309) (2.36000000,3.996816635) (2.38000000,4.025437200) (2.40000000,4.056358446) (2.42000000,4.089535451) (2.44000000,4.124930203) (2.46000000,4.162510973) (2.48000000,4.202251760) (2.50000000,4.244131816) (2.52000000,4.288135213) (2.54000000,4.334250482) (2.56000000,4.382470280) (2.58000000,4.432791104) (2.60000000,4.485213038) (2.62000000,4.539739532) (2.64000000,4.596377200) (2.66000000,4.655135649) (2.68000000,4.716027327) (2.70000000,4.779067385) (2.72000000,4.844273561) (2.74000000,4.911666071) (2.76000000,4.981267526) (2.78000000,5.053102844) (2.80000000,5.127199185) (2.82000000,5.203585889) (2.84000000,5.282294429) (2.86000000,5.363358362) (2.88000000,5.446813297) (2.90000000,5.532696862) (2.92000000,5.621048683) (2.94000000,5.711910363) (2.96000000,5.805325469) (2.98000000,5.901339523) (3.00000000,6.000000000) (3.02000000,5.925355660) (3.04000000,5.860712099) (3.06000000,5.805120444) (3.08000000,5.757766305) (3.10000000,5.717947457) (3.12000000,5.685055842) (3.14000000,5.658562952) (3.16000000,5.638007864) (3.18000000,5.622987402) (3.20000000,5.613147980) (3.22000000,5.608178809) (3.24000000,5.607806209) (3.26000000,5.611788825) (3.28000000,5.619913577) (3.30000000,5.631992222) (3.32000000,5.647858427) (3.34000000,5.667365254) (3.36000000,5.690383006) (3.38000000,5.716797368) (3.40000000,5.746507799) (3.42000000,5.779426133) (3.44000000,5.815475368) (3.46000000,5.854588604) (3.48000000,5.896708115) (3.50000000,5.941784542) (3.52000000,5.989776171) (3.54000000,6.040648310) (3.56000000,6.094372733) (3.58000000,6.150927190) (3.60000000,6.210294976) (3.62000000,6.272464544) (3.64000000,6.337429169) (3.66000000,6.405186645) (3.68000000,6.475739016) (3.70000000,6.549092343) (3.72000000,6.625256487) (3.74000000,6.704244930) (3.76000000,6.786074601) (3.78000000,6.870765738) (3.80000000,6.958341751) (3.82000000,7.048829112) (3.84000000,7.142257256) (3.86000000,7.238658489) (3.88000000,7.338067914) (3.90000000,7.440523367) (3.92000000,7.546065356) (3.94000000,7.654737017) (3.96000000,7.766584073) (3.98000000,7.881654799) (4.00000000,8.000000000) (4.02000000,7.887393958) (4.04000000,7.788577921) (4.06000000,7.702218628) (4.08000000,7.627170949) (4.10000000,7.562446636) (4.12000000,7.507189125) (4.14000000,7.460653064) (4.16000000,7.422187567) (4.18000000,7.391222434) (4.20000000,7.367256724) (4.22000000,7.349849246) (4.24000000,7.338610595) (4.26000000,7.333196440) (4.28000000,7.333301862) (4.30000000,7.338656532) (4.32000000,7.349020604) (4.34000000,7.364181198) (4.36000000,7.383949376) (4.38000000,7.408157536) (4.40000000,7.436657152) (4.42000000,7.469316815) (4.44000000,7.506020533) (4.46000000,7.546666235) (4.48000000,7.591164470) (4.50000000,7.639437268) (4.52000000,7.691417129) (4.54000000,7.747046138) (4.56000000,7.806275186) (4.58000000,7.869063277) (4.60000000,7.935376914) (4.62000000,8.005189556) (4.64000000,8.078481139) (4.66000000,8.155237641) (4.68000000,8.235450705) (4.70000000,8.319117300) (4.72000000,8.406239414) (4.74000000,8.496823788) (4.76000000,8.590881676) (4.78000000,8.688428632) (4.80000000,8.789484317) (4.82000000,8.894072336) (4.84000000,9.002220083) (4.86000000,9.113958616) (4.88000000,9.229322531) (4.90000000,9.348349871) (4.92000000,9.471082028) (4.94000000,9.597563671) (4.96000000,9.727842677) (4.98000000,9.861970076) (5.00000000,10.000000000) (5.02000000,9.849432256) (5.04000000,9.716443744) (5.06000000,9.599316813) (5.08000000,9.496575594) (5.10000000,9.406945816) (5.12000000,9.329322408) (5.14000000,9.262743176) (5.16000000,9.206367271) (5.18000000,9.159457466) (5.20000000,9.121365467) (5.22000000,9.091519684) (5.24000000,9.069414980) (5.26000000,9.054604055) (5.28000000,9.046690148) (5.30000000,9.045320842) (5.32000000,9.050182781) (5.34000000,9.060997142) (5.36000000,9.077515747) (5.38000000,9.099517704) (5.40000000,9.126806504) (5.42000000,9.159207498) (5.44000000,9.196565698) (5.46000000,9.238743866) (5.48000000,9.285620826) (5.50000000,9.337089995) (5.52000000,9.393058086) (5.54000000,9.453443965) (5.56000000,9.518177639) (5.58000000,9.587199364) (5.60000000,9.660458851) (5.62000000,9.737914568) (5.64000000,9.819533108) (5.66000000,9.905288637) (5.68000000,9.995162395) (5.70000000,10.089142258) (5.72000000,10.187222341) (5.74000000,10.289402646) (5.76000000,10.395688751) (5.78000000,10.506091525) (5.80000000,10.620626883) (5.82000000,10.739315559) (5.84000000,10.862182910) (5.86000000,10.989258742) (5.88000000,11.120577148) (5.90000000,11.256176375) (5.92000000,11.396098701) (5.94000000,11.540390325) (5.96000000,11.689101282) (5.98000000,11.842285352) (6.00000000,12.000000000) (6.02000000,11.831673720) (6.04000000,11.685134960) (6.06000000,11.558300918) (6.08000000,11.449384445) (6.10000000,11.356844949) (6.12000000,11.279348819) (6.14000000,11.215737282) (6.16000000,11.165000101) (6.18000000,11.126253937) (6.20000000,11.098724415) (6.22000000,11.081731200) (6.24000000,11.074675490) (6.26000000,11.077029498) (6.28000000,11.088327558) (6.30000000,11.108158573) (6.32000000,11.136159574) (6.34000000,11.172010209) (6.36000000,11.215428006) (6.38000000,11.266164293) (6.40000000,11.324000663) (6.42000000,11.388745915) (6.44000000,11.460233388) (6.44948974,11.496469324)};
\addplot[only marks,mark=*,mark size=1.5pt,red!65!black]
  coordinates {(2,4) (3,6) (4,8) (5,10) (6,12)};
\end{axis}
\end{tikzpicture}\hfill
\begin{tikzpicture}
\begin{axis}[width=.40\textwidth,height=5.4cm,
  xmin=2,xmax=2.4,ymin=3.84,ymax=4.12,
  xlabel={$\lambda$},xtick={2,2.2,2.4},ytick={3.85,3.95,4.05},
  scaled ticks=false,grid=major,grid style={gray!15},
  tick label style={font=\small},label style={font=\small}]
\addplot[blue!65!black,very thick] coordinates {(2.000000,4.0000000000) (2.005000,3.9902126491) (2.010000,3.9808433679) (2.015000,3.9718816391) (2.020000,3.9633173619) (2.025000,3.9551408332) (2.030000,3.9473427280) (2.035000,3.9399140825) (2.040000,3.9328462772) (2.045000,3.9261310209) (2.050000,3.9197603365) (2.055000,3.9137265465) (2.060000,3.9080222597) (2.065000,3.9026403588) (2.070000,3.8975739885) (2.075000,3.8928165440) (2.080000,3.8883616604) (2.085000,3.8842032024) (2.090000,3.8803352549) (2.095000,3.8767521139) (2.100000,3.8734482772) (2.105000,3.8704184368) (2.110000,3.8676574707) (2.115000,3.8651604356) (2.120000,3.8629225596) (2.125000,3.8609392354) (2.130000,3.8592060142) (2.135000,3.8577185991) (2.140000,3.8564728396) (2.145000,3.8554647258) (2.150000,3.8546903832) (2.155000,3.8541460676) (2.160000,3.8538281600) (2.165000,3.8537331624) (2.170000,3.8538576932) (2.175000,3.8541984829) (2.180000,3.8547523699) (2.185000,3.8555162972) (2.190000,3.8564873082) (2.195000,3.8576625431) (2.200000,3.8590392362) (2.205000,3.8606147119) (2.210000,3.8623863819) (2.215000,3.8643517425) (2.220000,3.8665083712) (2.225000,3.8688539245) (2.230000,3.8713861349) (2.235000,3.8741028087) (2.240000,3.8770018235) (2.245000,3.8800811257) (2.250000,3.8833387286) (2.255000,3.8867727099) (2.260000,3.8903812101) (2.265000,3.8941624302) (2.270000,3.8981146301) (2.275000,3.9022361265) (2.280000,3.9065252912) (2.285000,3.9109805498) (2.290000,3.9156003796) (2.295000,3.9203833083) (2.300000,3.9253279126) (2.305000,3.9304328165) (2.310000,3.9356966902) (2.315000,3.9411182487) (2.320000,3.9466962502) (2.325000,3.9524294955) (2.330000,3.9583168263) (2.335000,3.9643571241) (2.340000,3.9705493094) (2.345000,3.9768923404) (2.350000,3.9833852120) (2.355000,3.9900269550) (2.360000,3.9968166348) (2.365000,4.0037533509) (2.370000,4.0108362355) (2.375000,4.0180644532) (2.380000,4.0254372000) (2.385000,4.0329537021) (2.390000,4.0406132157) (2.395000,4.0484150259) (2.400000,4.0563584463)};
\addplot[only marks,mark=*,mark size=1.8pt,red!65!black]
  coordinates {(2.1646512225,3.8537326280)};
\end{axis}
\end{tikzpicture}
\caption{The exact extremal function through $4+\sqrt6$ (left), and the unique
minimum on $(2,3)$ (right).  Both curves use the analytic formulas
of \cref{thm:main-intervals}.}
\label{fig:exact-region}
\end{figure}

\section{Integer parameters and ideal PTE solutions}
\label{sec:integer}

\subsection{Parseval reduction and the equality case}

At integer parameters the normalized weighted integral is a sum of coefficient
squares.  Divisibility by a power of $1-z$ then turns the minimization
into a problem about equal power sums.

For a coefficient polynomial $Q=\sum_jb_jz^j$, write
$\norm{Q}_1=\sum_j|b_j|$ and $\norm{Q}_2^2=\sum_jb_j^2$.
Divisibility by $(1-z)^m$ is equivalent to
\begin{equation}
\label{eq:moments}
\sum_j j^r b_j=0\qquad(0\le r<m).
\end{equation}
Indeed, derivatives at one give the corresponding falling-factorial
moments, and the falling factorials and ordinary powers span the same
polynomial space.  This is the standard incidence-polynomial
formulation of the PTE problem \cite{BorweinIngalls1994,Cipu2004}.

\begin{lemma}[The integer moment lower bound]
\label{lem:integer-mass}
If $Q\ne0$ is an integer polynomial divisible by $(1-z)^m$, then its
positive and negative coefficient masses are equal to an integer
$s\ge m$.  Consequently
\begin{equation}
\label{eq:integer-mass}
\norm{Q}_2^2\ge\norm{Q}_1=2s\ge2m.
\end{equation}
\end{lemma}

\begin{proof}
Replace each positive coefficient $b_j$ by $b_j$ copies of the integer
$j$, and each negative coefficient by $-b_j$ copies in a second
multiset.  The identities in \cref{eq:moments} give equal cardinalities $s$
and equal power sums through degree $m-1$.  If $s<m$, their first
$s$ power sums agree.  Newton's identities then imply that their
elementary symmetric functions agree, so the two monic polynomials
having these multisets as roots coincide.  The multisets are identical.
Their supports were disjoint, which contradicts $Q\ne0$.
Finally, $b_j^2\ge|b_j|$ for every integer coefficient.
\end{proof}

\begin{theorem}[Arithmetic reduction]
\label{thm:integer-reduction}
The minimum in \cref{eq:M-definition} exists, and
$F(m)=2\pi\cM_m\ge4\pi m$.  Equality holds exactly when a
multiplicity-free ideal PTE pair of size $m$ exists.  In that event,
all minimizing polynomials are obtained from such pairs by
\begin{equation}
\label{eq:pte-quotient}
P(z)=\frac{\sum_{a\in A}z^a-\sum_{b\in B}z^b}{(1-z)^m},
\end{equation}
after a common translation to nonnegative exponents and an interchange
of $A,B$, if necessary, to impose the leading coefficient condition.
\end{theorem}

\begin{proof}
The admissible class for $\cM_m$ is nonempty, since it contains
$(1-z)^m$.  Its squared norms are positive integers, so a least value
is attained.  The map $P\mapsto Q=(1-z)^mP$ is a bijection from monic
integer polynomials to this class.  Conversely, division by the monic
polynomial $(z-1)^m$ shows that $Q/(1-z)^m\in\Z[z]$, and the
specified leading coefficient makes the quotient monic.  Parseval gives
\[
\cE_m(P)=\frac1{2\pi}\int_{-\pi}^{\pi}|Q(e^{i\theta})|^2\dd\theta
=\norm{Q}_2^2.
\]
The lower bound follows from \cref{lem:integer-mass}.
If $\norm{Q}_2^2=2m$, equality throughout \cref{eq:integer-mass}
forces positive mass $m$ and coefficients in $\{-1,0,1\}$.
Their positive and negative supports are the desired disjoint sets.
Conversely, such sets give a polynomial of squared norm $2m$ and
satisfy \cref{eq:moments}.  Common translation preserves the moment
identities by the binomial theorem, and interchange adjusts the sign.
This also proves the classification in \cref{eq:pte-quotient}.
\end{proof}

\begin{corollary}[Discreteness and elementary operations]
\label{cor:M-operations}
For $m,n\ge1$,
\begin{equation}
\label{eq:M-operations}
\cM_m\in2\N,\qquad
\cM_m\le\cM_{m+1},\qquad
\cM_{m+n}\le\cM_m\cM_n.
\end{equation}
If $\cM_m=2m$, every minimizing $Q$ has a zero of exactly order $m$
at one.  If equality is impossible, then $F(m)\ge4\pi(m+1)$.
\end{corollary}

\begin{proof}
Modulo two, $\sum b_j^2\equiv\sum b_j=0$.
Changing the sign of an order-$(m+1)$ admissible polynomial makes it
admissible at order $m$, proving monotonicity.  Choose minimizers
$Q_m,Q_n$ and an integer $L>\deg Q_m$.  The coefficients of
$Q_m(z)Q_n(z^L)$ are products without overlap, so their squared sum
is $\cM_m\cM_n$.  The zero at one has order at least $m+n$ and the
leading sign is correct.  The exact-order assertion follows by
applying \cref{lem:integer-mass} at order $m+1$.
\end{proof}

\subsection{Explicit integer values}

The pairs in \cref{tab:pte-small} have equal power sums through degree
$m-1$.  Their incidence polynomials have the required leading signs.
Thus they give $F(m)=4\pi m$ for $1\le m\le6$.

\begin{table}[htbp]
\centering
\caption{Multiplicity-free ideal PTE pairs for the first six parameters.
The degree is that of the monic quotient in \cref{eq:pte-quotient}.}
\label{tab:pte-small}
\small
\begin{tabular}{@{}ccll@{}}
\toprule
$m$ & degree & $A_m$ & $B_m$\\
\midrule
1&0&$\{0\}$&$\{1\}$\\
2&1&$\{0,3\}$&$\{1,2\}$\\
3&3&$\{0,4,5\}$&$\{1,2,6\}$\\
4&7&$\{0,4,7,11\}$&$\{1,2,9,10\}$\\
5&13&$\{0,4,8,16,17\}$&$\{1,2,10,14,18\}$\\
6&16&$\{0,5,6,16,17,22\}$&$\{1,2,10,12,20,21\}$\\
\bottomrule
\end{tabular}
\end{table}

For $m=7,8,9,10,12$, the following pairs give the remaining values in
\cref{thm:main-integer}:
\begin{equation}
\label{eq:large-pte}
\begin{aligned}
A_7&=\{0,18,27,58,64,89,101\},\\
B_7&=\{1,13,38,44,75,84,102\},\\
A_8&=\{0,4,9,23,27,41,46,50\},\\
B_8&=\{1,2,11,20,30,39,48,49\},\\
A_9&=\{0,24,30,83,86,133,157,181,197\},\\
B_9&=\{1,17,41,65,112,115,168,174,198\},\\
A_{10}&=\{0,12,125,213,214,412,413,501,614,626\},\\
B_{10}&=\{5,6,133,182,242,384,444,493,620,621\},\\
A_{12}&=\{0,11,24,65,90,129,173,212,237,278,291,302\},\\
B_{12}&=\{3,5,30,57,104,116,186,198,245,272,297,299\}.
\end{aligned}
\end{equation}
The size-seven pair is recorded in
\cite[Section~5.4.2, p.~48]{Caley2012}.  The size-eight pair is the expansion of the pure
product with lengths $(1,2,3,5,7,8,11,13)$ listed in
\cite[Table~1]{Cipu2004}.  The size-nine, size-ten and size-twelve pairs are obtained
by translation and, where necessary, interchange from the symmetric
examples in \cite[equations~(3)--(5)]{CoppersmithEtAl2024};
see also \cite{BorweinLisonekPercival2003}.
The accompanying program verifies the moment identities for every
displayed pair using integer arithmetic.  The quotient degrees for
$m=7,8,9,10,12$ are $95,42,189,616,290$, respectively.

The size-twelve pair also gives an admissible polynomial at order eleven
after changing its sign.  Hence $22\le\cM_{11}\le24$.
By parity, $\cM_{11}\in\{22,24\}$, proving the stated two-value
alternative.  The value $22$ is equivalent to the existence of a
multiplicity-free ideal pair of size eleven.  The symmetric
search in \cite[Section~4.1 and Table~2]{CoppersmithEtAl2024} excludes
such integer solutions up to height $3500$ in that symmetric class.
Here height means $\max_{a\in A}|a|$ in the centered normalization
$B=-A$.
The general ideal existence question remains open. See also the
discussion in \cite{CrootMaoYip2026}.

\begin{remark}[Extremizers need not be palindromic]
\label{rem:nonpalindromic}
The pair $\{0,9,10\},\{1,6,12\}$ has equal first and second moments.
It gives the nonpalindromic minimizer at $m=3$
\[
1+2z+3z^2+4z^3+5z^4+6z^5+6z^6+5z^7+3z^8+z^9.
\]
Indeed its third difference is
$1-z-z^6+z^9+z^{10}-z^{12}$.
Consequently palindromicity cannot be imposed as a general search
restriction.  Palindromicity is therefore not imposed in the coefficient
searches reported below.
\end{remark}

\section{Partial sums of squared differences}
\label{sec:prefix}

Fix an integer $k\ge1$. For $P\in\cP$, put $Q=(1-z)^kP=\sum_i q_i z^i$ and
\[
 V_h(Q)=\norm{(1-z^h)Q}_2^2=\sum_i(q_{i+h}-q_i)^2
 \qquad(h\ge1).
\]
We bound the partial sums of these integers. For $0<\alpha<1$, write
\begin{align}
 B_k(\alpha)&=2k\cC(\alpha)-2(k-1)d_1
 =2\frac{k+\alpha}{1+\alpha}\cC(\alpha),\label{eq:baseline}\\
 L_k(\alpha)&=B_k(\alpha)+2(d_1-d_2).\label{eq:second-level}
\end{align}
Here and below $d_h=d_h(\alpha)$. The first expression is the limiting
energy of two singletons and $k-1$ adjacent pairs of equal signs
when all distances between groups tend to infinity.
Increasing the width of one pair from one to two gives the second expression.

\subsection{Selection and insertion}

For $0<t<1$ define
\begin{equation}
\label{eq:geometric}
 G_t(q)=\sum_i q_i^2-(1-t)\sum_{i<j}q_iq_jt^{j-i-1}
       =\frac{1-t}{2}\sum_{h\ge1}V_h(Q)t^{h-1}.
\end{equation}
The positive measure
\[
 d\nu_\alpha(t)=\frac{2\sin(\pi\alpha)}{\pi}
 t^{-\alpha}(1-t)^{2\alpha-1}\dd t
\]
has mass $\cC(\alpha)$, and
$\int_0^1(1-t)t^{h-1}\dd\nu_\alpha(t)=2d_h$ by
\cref{eq:kernel-integral,eq:kernel-sum}. Thus
$\cE_{k+\alpha}(P)=\int_0^1G_t(q)\dd\nu_\alpha(t)$.

For power series write $U\succeq V$ when every Taylor coefficient of
$U-V$ at zero is nonnegative. In an ordered list of nonzero coefficients,
a run is a maximal consecutive string of one sign, ignoring zero sites.
The width of a pair is the difference of its exponents.
We use the following alternating pattern of unit signs, up to overall sign,
with $k+1$ runs of sizes
\begin{equation}
\label{eq:pattern}
 1,\ \underbrace{2,\ldots,2}_{k-1},\ 1.
\end{equation}

\begin{lemma}[Selection of an alternating pattern]
\label{lem:selection}
Expand each nonzero $q_i$ into $|q_i|$ consecutive copies of its sign,
retaining each zero site once, and denote the resulting sequence by $b$.
Then
\[
 \frac{G_t(q)-G_t(b)}{(1-t)^2}\succeq0.
\]
If some $|q_i|\ge2$, the left side dominates $1/(1-t)$ coefficientwise.
The nonzero entries of $b$ contain a subsequence of the form \eqref{eq:pattern}.
\end{lemma}

\begin{proof}
By \cref{eq:geometric}, two original sites $i<j$ contribute
$(q_i-q_j)^2t^{j-i-1}/(2(1-t))$ to $G_t(q)/(1-t)^2$.
Every distance between their copies is at least $j-i$. The total squared
difference between copies is at most $(q_i-q_j)^2$.
For equal signs it is zero, for opposite signs use
$4|q_iq_j|\le(|q_i|+|q_j|)^2$, and against a zero use $|q_i|\le q_i^2$.
Copies of a single site have zero mutual difference.
This proves the series comparison, since
$t^u/(1-t)\succeq t^v/(1-t)$ for $u\le v$.
At each of the two exterior edges of the nonempty set
$\{i:|q_i|\ge2\}$ the squared difference drops by at least one.
The two contributions at distance one give the stronger assertion.

The coefficients of $Q/(1-z)$ are the partial sums of the $q_i$.
Since this polynomial vanishes at one to order at least $k-1$,
Descartes' rule of signs supplies $k$ nonzero partial sums of alternating
sign in increasing order of index. For $k=1$ choose any nonzero partial sum.
The sum of $q_i$ up to the first index, the successive sums between
indices, and the sum after the last index alternate in sign and have
absolute values at least $1,2,\ldots,2,1$, since $\sum q_i=0$.
Choosing the requisite copies in each part proves the claim.
\end{proof}

\begin{lemma}[Insertion of a sign]
\label{lem:insertion}
Insert one site of sign $s\in\{1,-1\}$ at a cut in a sequence with
entries in $\{-1,0,1\}$, shifting the right part by one place.
Let $u_j,v_j$ denote the entries on the two sides counted outwards
from $j=0$, and put $U=\sum_{j\ge0}u_jt^j$, $V=\sum_{j\ge0}v_jt^j$.
The increase in $G_t$ is
\begin{equation}
\label{eq:insert}
 (1-s(1-t)U)(1-s(1-t)V).
\end{equation}
After division by $(1-t)^2$ this increase has nonnegative integer coefficients.
\end{lemma}

\begin{proof}
The diagonal term increases by one. The interactions with the new site
contribute $-s(1-t)(U+V)$, and the changed distances across the cut
contribute $(1-t)^2UV$. After division the factors are the series
with coefficients $1-su_j$ and $1-sv_j$.
\end{proof}

To select \eqref{eq:pattern}, delete all other nonzero sites of $b$,
closing up the sequence by one place at each deletion and retaining
every original zero. Denote the selected sequence by $p$.
The reverse insertions give a coefficientwise comparison by
\cref{lem:insertion}. The selected sites need not satisfy any moment condition.

\begin{lemma}[Energy of the selected pairs]
\label{lem:pair-bound}
For a sequence $p$ of the form \eqref{eq:pattern} with interior widths
$w_1,\ldots,w_{k-1}$,
\[
 \frac{G_t(p)-(k+1)-(k-1)t}{(1-t)^2}
 \succeq\sum_{j=1}^{k-1}\frac{1-t^{w_j-1}}{1-t}.
\]
The difference of the two sides is positive for $0<t<1$.
For each gap $h$ between the last site of one run and the first of
the next, that difference dominates $t^{h-1}$ coefficientwise.
\end{lemma}

\begin{proof}
The diagonal and within-run terms give the displayed sum after
subtraction and division. Fix a site and look to its right beyond
its own run. Each subsequent run of the same sign can be matched
injectively to the preceding run of the opposite sign, since this
preceding run has two sites. Matched distances $a<b$ contribute
$(t^{a-1}-t^{b-1})/(1-t)$, and an unmatched opposite sign at
distance $a$ contributes $t^{a-1}/(1-t)$. All these series have
nonnegative coefficients. In particular the interaction across
each specified gap gives a term of degree $h-1$.
\end{proof}

\subsection{Partial sums and the normalized error}

\begin{theorem}[Partial sums of squared differences]
\label{thm:prefix}
For $n\ge0$ the numbers
\begin{equation}
\label{eq:prefix}
 a_n=a_n(Q)=\frac12\sum_{h=1}^{n+1}V_h(Q)-(k+1)-2kn
\end{equation}
are nonnegative integers. For $0<\alpha<1$ put
\begin{equation}
\label{eq:defect}
 A_{k,P}(\alpha)=\frac{\cE_{k+\alpha}(P)-B_k(\alpha)}{2(d_1-d_2)},
 \qquad
 A_k(\alpha)=\frac{F(k+\alpha)/(2\pi)-B_k(\alpha)}{2(d_1-d_2)}.
\end{equation}
Then
\begin{equation}
\label{eq:moment-series}
 A_{k,P}(\alpha)=\sum_{n\ge0}a_n\,\frac{(1-\alpha)_n}{(3+\alpha)_n},
 \qquad A_k(\alpha)=\inf_{P\in\cP} A_{k,P}(\alpha),
\end{equation}
where $(x)_n=x(x+1)\cdots(x+n-1)$ and $(x)_0=1$.
Every individual polynomial satisfies $\cE_{k+\alpha}(P)>B_k(\alpha)$.
\end{theorem}

\begin{proof}
The three lemmas give the coefficientwise inequality
\[
 \frac{G_t(q)-(k+1)-(k-1)t}{(1-t)^2}
 =\sum_{n\ge0}a_n t^n\succeq0.
\]
Indeed \cref{eq:geometric} gives exactly \cref{eq:prefix}, and each
$V_h$ is even since the coefficients of $(1-z^h)Q$ sum to zero.
Strict positivity for $0<t<1$ follows from \cref{lem:pair-bound}.
The integral of $(k+1)+(k-1)t$ is $B_k(\alpha)$.
Dividing $(1-t)^2\dd\nu_\alpha$ by its mass $2(d_1-d_2)$ gives the
beta distribution with parameters $1-\alpha$ and $2+2\alpha$.
Integrating the nonnegative series term by term gives \cref{eq:moment-series}.
\end{proof}

\begin{corollary}[Approach to the first bound]
\label{cor:baseline}
At a fixed $0<\alpha<1$, a sequence of energies tends to $B_k(\alpha)$
if and only if, eventually, the $k$th differences consist of
\eqref{eq:pattern} with all widths one and all gaps between successive
runs tending to infinity.
\end{corollary}

\begin{proof}
Every fixed $a_n$ must eventually vanish by \cref{eq:moment-series}.
Expansion of a repeated coefficient would contribute to $a_0$.
If any site was deleted, restore one first. On either side of its cut
at least one of the first three entries differs from the inserted sign,
since the selected pattern has no three consecutive equal nonzero entries.
Thus \cref{lem:insertion} contributes a positive coefficient of degree
at most four. The assertions about widths and gaps follow from
\cref{lem:pair-bound}. Conversely the cross terms between distinct
runs tend to zero by \cref{lem:fourier}.
\end{proof}

\section{The arithmetic of the alternating pairs}
\label{sec:pair-arithmetic}

\subsection{Pair centers and a lower bound for the width}
\label{sec:obstruction}

Consider $2k$ distinct integer exponents with two singletons at the ends and $k-1$ pairs between them. The signs alternate from one group to the next. Translate the exponents to have minimum~$0$ and maximum~$N$, then apply $x\mapsto 2x-N$. Choose the overall sign so that $N$ has sign~$+1$. In decreasing order the groups are
\begin{equation*}
  \{N\},\quad \{y_1+w_1,y_1-w_1\},\quad \ldots,\quad
  \{y_{k-1}+w_{k-1},y_{k-1}-w_{k-1}\},\quad \{-N\}\,.
\end{equation*}
Here $y_j$ is an integer and the width~$w_j$ is the distance between the two original exponents. The sign of the $j$th pair is $(-1)^j$, and the sign at $-N$ is $(-1)^k$. Vanishing of the first $k$ moments means that for every polynomial $f$ of degree less than~$k$,
\begin{equation}
\label{eq:pair-moments}
  f(N)+(-1)^k f(-N)+\sum_{j=1}^{k-1}(-1)^j
  \bigl(f(y_j+w_j)+f(y_j-w_j)\bigr)=0\,.
\end{equation}

When the pairs are narrow compared with~$N$, their scaled centers approach the interior extrema of the Chebyshev polynomial of degree~$k$. The quadratic dependence of the error on the widths will allow us to use integrality of the centers.

\begin{lemma}[Location of the pair centers]
\label{lem:cheb-perturb}
Let $k\ge2$ be fixed and put $W=\max_j w_j$. For every configuration satisfying~\eqref{eq:pair-moments},
\begin{equation}
\label{eq:cheb-perturb}
  y_j=N\cos(j\pi/k)+O_k(W^2/N),\qquad 1\le j<k\,.
\end{equation}
\end{lemma}

\begin{proof}
Set $u_j=y_j/N$ and $v_j=w_j^2/N^2$. After scaling the arguments in~\eqref{eq:pair-moments} by $1/N$, the equations for $f(x)=x^r$, $1\le r<k$, become a polynomial system in $u$ and~$v$. Indeed the odd powers of $\sqrt{v_j}$ cancel in each pair. At $v=0$ the system has the solution $x_j=\cos(j\pi/k)$. To see this, write the left side at these centers as
\begin{equation*}
  \sum_{j=0}^{2k-1}(-1)^j\cos^r(j\pi/k)=0\,.
\end{equation*}
Expanding the cosine power gives frequencies between $-r$ and $r$. Multiplication by $(-1)^j$ shifts them by~$k$, so none is divisible by~$2k$.

This solution is unique among weakly decreasing tuples. If $u$ is another such solution at $v=0$, combine the even-indexed $x_j$ with the odd-indexed $u_j$, using only $1\le j<k$. The resulting multiset and the one with the parities interchanged have size $k-1$ and the same power sums through degree~$k-1$. Newton's identities make the two multisets equal. Since the $x_j$ are distinct, each $x_j$ must occur among the $u_i$ with $i$ of the same parity as~$j$. Ordering now gives $u=x$.

As $v\to0$, compactness of $[-1,1]^{k-1}$ and uniqueness force every ordered solution to approach~$x$. The Jacobian with respect to $u$ at $(x,0)$ has entries $2(-1)^j r x_j^{r-1}$. It is invertible by the Vandermonde determinant. The implicit function theorem therefore gives $u_j=x_j+O_k(\max_i v_i)$ near $v=0$. Away from that neighborhood the bound follows from $|u_j-x_j|\le2$. Multiplying by~$N$ proves~\eqref{eq:cheb-perturb}.
\end{proof}

\begin{theorem}[Width obstruction]
\label{thm:obstruction}
For $k=6$ no configuration satisfying~\eqref{eq:pair-moments} has $w_j=1$ for all~$j$. For each fixed $k\ge7$ there is a constant $c_k>0$ such that every configuration satisfying~\eqref{eq:pair-moments} obeys
\begin{equation}
\label{eq:width-obstruction}
  W\ge c_k N^{(m-4)/(2m-4)},\qquad m=\varphi(2k)\,,
\end{equation}
where $\varphi$ is Euler's totient function. In particular, for every fixed $k\ge6$ the diameter $N$ is bounded when all the pairs are adjacent.
\end{theorem}

\begin{proof}
Suppose $k=6$ and all widths are one. The equations for $f(x)=x^r$ successively determine the signed sums $\sum_{j=1}^5(-1)^j y_j^r$ for $1\le r\le5$, since $(y+1)^r+(y-1)^r$ equals $2y^r$ plus terms of lower degree. The multiset argument in the proof of~\cref{lem:cheb-perturb} therefore gives uniqueness for each~$N$. Reflection preserves the equations, so the centers have the form $a,b,0,-b,-a$ with $a>b>0$. The second and fourth moments give
\begin{equation*}
  2(a^2-b^2)=N^2-1,\qquad
  2(a^2-b^2)(a^2+b^2+6)=N^4-1\,.
\end{equation*}
Thus $a^2+b^2=N^2-5$ and $(N-2b)(N+2b)=9$. Both factors are positive integers, which is impossible since the twelve distinct original exponents require $N\ge11$.

Now let $k\ge7$. Extend the centers by $y_0=N$, $y_k=-N$ and $y_{2k-j}=y_j$ for $1\le j<k$. Put $\zeta=e^{\pi i/k}$ and define
\begin{equation*}
  Y_a=\sum_{j=0}^{2k-1}y_j\zeta^{aj},\qquad a\in\Z/(2k)\Z\,.
\end{equation*}
By~\cref{lem:cheb-perturb} and orthogonality of the roots of unity,
\begin{equation*}
  Y_{\pm1}=kN+O_k(W^2/N),\qquad
  Y_a=O_k(W^2/N)\quad(a\not\equiv\pm1\bmod 2k)\,.
\end{equation*}
It suffices to consider $W\le\delta_k N$ for a sufficiently small constant $\delta_k>0$, since the exponent in~\eqref{eq:width-obstruction} is less than one. In this range $Y_1\ne0$. As the $y_j$ are integers, $Y_1$ is an algebraic integer in $\Q(\zeta)$. The automorphisms of this cyclotomic field send $\zeta$ to $\zeta^a$ for the $m$ residue classes $a$ coprime to~$2k$. The absolute value of the field norm of $Y_1$ therefore satisfies
\begin{equation*}
  1\le \left|\prod_{\gcd(a,2k)=1}Y_a\right|
  \ll_k N^2\left(\frac{W^2}{N}\right)^{m-2}\,.
\end{equation*}
The only positive integers with totient at most four are $1,2,3,4,5,6,8,10,12$, as follows from the prime power formula for~$\varphi$. Thus $m>4$, and rearranging proves~\eqref{eq:width-obstruction}.
\end{proof}

\subsection{Exclusion of adjacent pairs at every diameter}
\label{sec:finiteobstruction}

When all widths equal one, evaluation at $-1$ gives an exponential lower bound on the diameter. We now make the approximation in~\cref{lem:cheb-perturb} precise enough to contradict this bound.

\begin{theorem}[Exclusion of adjacent pairs]
\label{thm:finiteobstruction}
No configuration of order $k\ge6$ satisfies~\eqref{eq:pair-moments} with $w_1=\cdots=w_{k-1}=1$.
\end{theorem}

\begin{proof}
The case $k=6$ follows from~\cref{thm:obstruction}. Fix $k\ge7$ and suppose such a configuration exists. Write $Q$ for its signed polynomial in the original coordinates from $0$ to $N$. Then $(1-z)^k\mid Q$. Each adjacent pair contributes zero to $Q(-1)$, so $|Q(-1)|\le2$ and divisibility by $2^k$ forces $Q(-1)=0$. Hence $(1+z)(1-z)^k\mid Q$ and $2^k\mid Q'(-1)$. Each pair contributes $\pm1$ to $Q'(-1)$, and the endpoint at $N$ contributes $\pm N$. Since $N\ge2k-1$, this gives
\begin{equation}
\label{eq:exponential-diameter}
  0<N-k+1\le |Q'(-1)|\le N+k-1,\qquad N\ge H_k:=2^k-k+1\,.
\end{equation}

\emph{Fourier coordinates.}
Put $h=1/N$, $\theta_j=j\pi/k$ and $x_j=\cos\theta_j$. We will prove that the sums $Y_a$ in the proof of~\cref{thm:obstruction} satisfy
\begin{equation}
\label{eq:effective-modes}
  0<Y_1\le\frac{101}{100}kN,\qquad
  |Y_a|\le\frac{5(k-a)^2}{4N}\quad(3\le a<k,\ a\text{ odd})\,.
\end{equation}
For unit widths the signed sums of powers of the centers are determined recursively by~\eqref{eq:pair-moments}. As in the case $k=6$, the multiset argument gives uniqueness among strictly decreasing real centers, and reflection then gives $y_{k-j}=-y_j$. We construct a solution of the real equations within the bounds~\eqref{eq:effective-modes}. Uniqueness identifies it with the assumed integer solution.

Write the candidate scaled centers as $x_j+t_j$ and impose $t_0=t_k=0$, $t_{k-j}=-t_j$. Extend $t_j$ by even reflection modulo~$2k$. The Fourier coefficients
\begin{equation*}
  b_a=\sum_{j=0}^{2k-1}t_j e^{ia\theta_j}
     =2\sum_{j=1}^{k-1} t_j\cos(a\theta_j)
\end{equation*}
are real and even in $a$, and the even frequencies vanish. We set $b_k=0$, which for odd $k$ is precisely the equation for the first moment. Let $I$ be the set of odd integers $a$ with $3\le a<k$. Choose the $b_a$ for $a\in I$ in the box
\begin{equation*}
  |b_a|\le \tfrac54(k-a)^2h^2\,.
\end{equation*}
The condition $t_0=0$ gives $b_1=-\sum_{a\in I}b_a$, and Fourier inversion gives
\begin{equation*}
  t_j=\frac1k\sum_{a\in I} b_a\bigl(\cos(a\theta_j)-\cos\theta_j\bigr),
  \qquad |t_j|\le D_k h^2,\qquad
  D_k=\frac{5(k-1)(k-2)(k-3)}{12k}\,.
\end{equation*}
Here we used $\sum_{a\in I}(k-a)^2=(k-1)(k-2)(k-3)/6$. These centers are strictly decreasing, since the smallest gap between successive $x_j$ is $1-\cos(\pi/k)\ge2/k^2$ and $D_k/H_k^2<1/k^2$.

\emph{The moment equations in the box.}
For $a\in I$, set $r=k-a$ and let $f$ be the polynomial with $f(0)=0$ and $f'=T_r$, where $T_r(\cos\theta)=\cos(r\theta)$. These polynomials span the nonconstant terms of parity $(-1)^k$ through degree $k-1$, with the linear term supplied separately when $k$ is odd. The opposite parity vanishes by reflection. Define
\begin{equation*}
  Lf(x)=\tfrac12\bigl(f(x+h)+f(x-h)\bigr)-f(x)\,.
\end{equation*}
At the nodes $x_j$ the alternating sum with half weight at each endpoint annihilates both $f$ and $Lf$, by the proof of~\cref{lem:cheb-perturb}. Also $(-1)^j f'(x_j)=\cos(a\theta_j)$. Subtracting the two identities at the nodes from the scaled moment equation gives
\begin{align}
  b_a&=Lf(1)+(-1)^k Lf(-1)-2\sum_{j=1}^{k-1}(-1)^j R_j,\label{eq:mode-map}\\
  R_j&=f(x_j+t_j)-f(x_j)-t_j f'(x_j)+Lf(x_j+t_j)-Lf(x_j)\,.\notag
\end{align}

We bound the right side of~\eqref{eq:mode-map} throughout the box. On $[-1,1]$ the derivative of $T_r$ has absolute value at most~$r^2$ by $\lvert\sin(r\theta)\rvert\le r\lvert\sin\theta\rvert$. More generally $\|T_r^{(s)}\|_\infty\le r^{2s}$ there. Indeed $T_r'(\cos\theta)=r\sin(r\theta)/\sin\theta$ expands as a nonnegative linear combination of cosines of order less than~$r$, with coefficients summing to~$r^2$. Iterating the expansion proves the estimate. Taylor expansion at the endpoints now gives
\begin{equation*}
  \max_{|x|\le1+h}|T_r^{(s)}(x)|\le r^{2s}e^{r^2h}
  \le \tfrac{23}{20}r^{2s}\,,
\end{equation*}
since $(k-3)^2/H_k\le16/122$. Consequently $|Lf(\pm1)|\le 23r^2h^2/40$ and $\max_{|x|\le1}|(Lf)'(x)|\le23r^4h^2/40$. Both $x_j$ and $x_j+t_j$ lie in $[-1,1]$, so Taylor's theorem gives
\begin{equation*}
  |R_j|\le \tfrac12 r^2 t_j^2+\tfrac{23}{40}r^4h^2|t_j|\,.
\end{equation*}
The absolute value of the right side of~\eqref{eq:mode-map} is therefore at most
\begin{equation*}
  r^2h^2\left(\frac{23}{20}+
  \frac{k-1}{H_k^2}\left(D_k^2+\frac{23}{20}(k-3)^2D_k\right)\right)
  <\frac54r^2h^2\,.
\end{equation*}
For the numerical bounds above, $H_{k+1}>2H_k$ and $D_{k+1}/D_k=k^2/((k+1)(k-3))\le49/32$ for $k\ge7$. Thus the two terms divided by $H_k^2$ decrease with $k$, and the parenthesis is less than $1.224$ at $k=7$.

The right sides of~\eqref{eq:mode-map} define a continuous map from the box to itself. Brouwer's fixed point theorem supplies the required real solution. By uniqueness its Fourier sums are those of the integer configuration. In particular $Y_a=Nb_a$ for $a\in I$ and $Y_1=N(k+b_1)$, with $|b_1|\le kD_k/(2H_k^2)<k/100$. This proves~\eqref{eq:effective-modes}.

\emph{The norm contradiction.}
The relation $y_{j+k}=-y_j$ implies that $Y_1/2=\sum_{j=0}^{k-1}y_j\zeta^j$ is an algebraic integer. It is real and nonzero. Its absolute norm from the maximal real subfield of $\Q(\zeta)$ is the product of $|Y_a|/2$ over $1\le a<k$ coprime to $2k$. Each factor with $a\in I$ is at most $5(k-a)^2/(8N)<1$. For $k=7,9$ the two indices besides~$1$ are respectively $(3,5)$ and $(5,7)$. In both cases the absolute norm is at most
\begin{equation*}
  \frac{101kN}{200}\frac{5\cdot16}{8N}\frac{5\cdot4}{8N}
  =\frac{101k}{8N}<1\,.
\end{equation*}
For $k=8$ or $k\ge10$ one has $\varphi(2k)\ge8$, so there are at least three indices besides~$1$. The absolute norm is then at most
\begin{equation*}
  \frac{101kN}{200}\left(\frac{5(k-3)^2}{8N}\right)^3
  \le\frac{101k}{200H_k^2}\left(\frac{5(k-3)^2}{8}\right)^3<1\,.
\end{equation*}
The last bound is less than $1/4$ at $k=8$ and decreases thereafter, since $(1+1/k)(1+1/(k-3))^6<4$ for $k\ge8$. Both cases contradict the nonzero integer norm.
\end{proof}

\section{Energy above the first bound}
\label{sec:second}

\subsection{Monotonicity of the normalized error}

\begin{lemma}[Vanishing higher coefficients]
\label{lem:flat}
Fix $k\ge2$. Suppose along a sequence of polynomials that for each
fixed $n\ge1$ the coefficient $a_n$ in \cref{eq:prefix} is eventually
zero. Then the $k$th differences eventually have the form
\eqref{eq:pattern} with widths at most two. Their diameters tend to infinity.
\end{lemma}

\begin{proof}
A coefficient of magnitude at least two gives $a_1\ge1$ by
\cref{lem:selection}. If any extra site has to be restored, insert it
first. In the two series in \cref{lem:insertion}, some coefficient of
index in $\{1,2,3\}$ on the left and some coefficient of index in
$\{0,1,2\}$ on the right are positive. Indeed, neither side has three
consecutive copies of the inserted sign. Thus $a_1+\cdots+a_5\ge1$.
This leaves exactly \eqref{eq:pattern}, and $a_1=0$ excludes every
width greater than two by \cref{lem:pair-bound}.
If diameters stay bounded along a subsequence, we may fix the polynomial
$Q$ up to translation. Then $a_n=0$ for every $n\ge1$, so
$V_h=4k$ for all $h\ge3$ by successive differences. But at the
diameter $h\ge2k-1\ge3$ the two endpoint coefficients contribute
a nonzero correlation, whereas $\norm{Q}_2^2=2k$.
\end{proof}

\begin{theorem}[Monotonicity]
\label{thm:monotonicity}
For $0<\alpha<\beta<1$, put
$\rho=(1-\beta)(3+\alpha)/((3+\beta)(1-\alpha))<1$. Then
\begin{align*}
 A_{k,P}(\beta)&\le a_0+\rho\bigl(A_{k,P}(\alpha)-a_0\bigr),\\
 A_k(\beta)&\le\floor{A_k(\alpha)}
              +\rho\bigl(A_k(\alpha)-\floor{A_k(\alpha)}\bigr).
\end{align*}
In particular $A_k$ is nonincreasing, and for every $k\ge7$ it is
strictly decreasing.
\end{theorem}

\begin{proof}
For $n\ge1$ the ratio of the weights in \cref{eq:moment-series} at
$\beta$ and $\alpha$ is at most the ratio $\rho$ of their first
factors. Along a minimizing sequence at $\alpha$ the integer $a_0$
is eventually at most $\floor{A_k(\alpha)}$. These observations give
both inequalities. If $A_k(\beta)=A_k(\alpha)$, then
$A_{k,P}(\alpha)-a_0$ tends to zero along that sequence. Each fixed
$a_n$ with $n\ge1$ must eventually vanish. For $k\ge7$ this contradicts
\cref{lem:flat,thm:obstruction}.
\end{proof}

\subsection{The cost of additional mass}

\begin{lemma}[Two extra signs]
\label{lem:extra}
If $\norm{Q}_1>2k$, then
\[
 \cE_{k+\alpha}(P)>B_k(\alpha)+2\bigl(\cC(\alpha)-2d_1-2d_2\bigr).
\]
If a sequence with this excess mass approaches the right side at fixed
$\alpha$, then eventually all its coefficients in $Q$ have magnitude
at most one. Its nonzero coefficients form \eqref{eq:pattern} with one
positive and one negative interior pair extended to a triple. The sites
of each run are consecutive and the gaps between runs tend to infinity.
\end{lemma}

\begin{proof}
The expanded sequence and the selected pattern both have sum zero.
Restore one deleted sign of each kind first.
We claim that inserting either sign alone into the selected sequence
costs at least $t^2$ in $G_t$. In \cref{eq:insert} count the two tails
with their signs multiplied by the inserted sign $s$.
A tail beginning with a whole interior run has signed sum at most
$1+t$ if that run has sign $s$, and at most zero otherwise.
Indeed, successive opposite runs can be matched as in
\cref{lem:pair-bound}. The same bounds hold for a terminal singleton.
At a cut between runs the factors in \cref{eq:insert} are therefore
at least $t^2$ and one, in some order. At an exterior cut the tail
beginning with an endpoint has signed sum at most one if that endpoint
has sign $s$, and at most $t(1+t)$ otherwise, by omitting the endpoint. In the latter case $1-t+t^3-t^2=(1-t)^2(1+t)\ge0$.

At a cut inside a pair, suppose the nearer site on one side is at
index $j$ in its tail. If the pair has sign $s$, the signed sum on
that side is at most $t^j$. For the other sign it is at most
$t^j(-1+t+t^2)\le1$. Thus both factors are at least $t$.
This proves the claim. The presence of the first restored sign cannot
reduce the cost of inserting the opposite sign. In the affected signed
tail a suffix of sum $S$ is replaced by $-1+tS\le S$ since
$S\ge-1/(1-t)$. The two insertions therefore cost at least $2t^2$.
Integration gives the asserted bound, with strictness from the
interaction between the selected runs.

For convergence to the bound, the expansion loss must tend to zero,
so \cref{lem:selection} excludes repeated coefficients.
A third insertion would cost at least $t^{2k+2}$, since a tail with
$p$ nonzero sites gives a factor at least $t^p$ in \cref{eq:insert}.
The selected pattern must have unit widths and diverging gaps by
\cref{lem:pair-bound}. Pass to a subsequence on which the two cuts
have fixed or divergent distances to each selected site. In the limit
each cut sees at most one run at finite distance. If it sees none,
the cost of the single insertion tends to one. If it sees a singleton
or an opposite sign, the limiting cost is at least $t$.
For a pair of the same sign the minimum $t^2$ occurs exactly when the
new site forms a consecutive triple with that pair. All larger limiting
costs on $0<t<1$ give a strict integral gap by Fatou's lemma.
Thus the two signs extend distinct interior pairs as claimed.
\end{proof}

\subsection{Excluding the limiting configuration with two triples}

The following Diophantine estimate is needed only at the endpoint
$\alpha=\sqrt6-2$ of the second bound. It rules out two additional
signs extending pairs to triples along a minimizing sequence at
order six.

\begin{lemma}[Two triples at order six]
\label{lem:two-triples}
Let $Q\in\Z[z]$ be nonzero and divisible by $(1-z)^6$.  Suppose its
nonzero coefficients, in increasing order of exponent, form seven
successive runs of alternating signs, starting with a positive run.
Both end runs have mass one.  Of the five interior runs, one positive
and one negative run have mass three and the others have mass two.
Here mass means the sum of absolute coefficients in the run.
Let $N$ be the diameter of the support and $W$ the largest diameter
of a run.  For every $0<\varepsilon<1/4$,
\[
  1+W\gg_\varepsilon N^{1/4-\varepsilon}.
\]
In particular, these configurations have bounded diameter if each
run consists of consecutive unit coefficients of its sign.
\end{lemma}

\begin{proof}
Number the runs from $0$ to $6$.  By reflection we may place the
positive triple at index $2$.  If the negative triple is at index $5$,
the partial sums at run ends are
$1,-1,2,0,2,-1,0$.  Since the partial sums are monotone within each
run, the coefficients of $Q/(1-z)$ have only three sign changes
after zeros are omitted.  This contradicts Descartes' rule of signs
at the root $1$ of multiplicity at least five.  In the remaining
cases the negative triple is at index $1$ or $3$, and no proper
nonempty initial set of runs has signed mass zero.

Suppose that $N\to\infty$ along a sequence with
$1+W\le N^{1/4-\varepsilon}$.  Pass to a fixed pattern of signed
masses $m_j$ and scale the support to $[0,1]$.  Let $u_j$ be the
mean exponent in run $j$ after scaling, counted with multiplicity.
Pass to limits $u_j\to v_j$.  In particular $u_0=v_0=0$ and
$u_6=v_6=1$.  Taylor expansion about each mean and the vanishing
moments give
\[
 \sum_{j=0}^6m_j u_j^r=O(W^2/N^2),\qquad 0\le r\le5.
\]
The $v_j$ are distinct.  Otherwise at most six distinct points
remain, and the Vandermonde system for the limiting moments forces
the total signed mass at each to be zero, contradicting the initial
mass condition.  The Jacobian of the equations for $1\le r\le5$
in the five interior coordinates has entries $r m_j v_j^{r-1}$.
It is invertible, so the inverse function theorem gives
\begin{equation}
\label{eq:triple-error}
 u_j-v_j=O(W^2/N^2).
\end{equation}

Apply the affine map sending the limiting positive and negative
triple means to $0$ and $1$, respectively.  Write $A$ for the
positive pair mean, $B,C$ for the two endpoints, and $b,c$ for
the negative pair means in these coordinates.  We show that $b,c$
are algebraic and $1,b,c$ are linearly independent over $\Q$.
Put $d=b+c$ and $e=bc\ne0$.  Newton's identities for the moments
through degree five imply that the monic polynomials
\[
 P(z)=z^3(z-A)^2(z-B)(z-C),\qquad
 R(z)=(z-1)^3(z^2-dz+e)^2
\]
differ by a polynomial of degree at most one.  Equating the
coefficients of $z^2$ gives $d^2+2e+6de+3e^2=0$.  With
$p=d/e$ and $g=p^2+6p+3$ this yields $e=-2/g$ and $d=-2p/g$.
Set
\[
 T(z)=(z-1)^3(gz^2+2pz-2)^2,\qquad
 U(z)=\frac{T(z)-T(0)-zT'(0)}{z^3}.
\]
The quartic $U=g^2P/z^3$ has a double root at $A$.  Expanding its
discriminant gives
\begin{align*}
 0&=\operatorname{disc}_z U=-1728g^6 f(p),\\
 f(X)&=X^6+30X^5+291X^4+1124X^3+1587X^2+894X+173.
\end{align*}
The sextic is irreducible modulo $11$.  Indeed, the Euclidean
algorithm in $\mathbb F_{11}[X]$ gives
$\gcd(f,X^{11^j}-X)=1$ for $j=2,3$, excluding every factor of
degree at most three.  Thus $p$ has degree six, $d$ is irrational,
and $b,c$ are algebraic.  If $1,b,c$ were dependent, both $b$ and
$c$ would be rational affine functions of $d$, so
$e=a_2d^2+a_1d+a_0$ with $a_i\in\Q$.  This gives
\[
 -2g=4a_2p^2-2a_1pg+a_0g^2,
\]
an impossible polynomial relation of degree at most four.  Indeed
the fourth and third powers would force $a_0=a_1=0$, leaving
unequal constant terms.

For each finite configuration use the affine map determined by its
own triple means.  The two negative pair means then have a common
denominator $q\asymp N$.  One can take $q$ to be six times the
absolute difference of the two original unscaled triple means.
By \cref{eq:triple-error} the errors in approximating $b,c$ are
$O(q^{-3/2-2\varepsilon})$.  Schmidt's simultaneous approximation
theorem \cite[p.~189, Corollary to Theorem~1]{Schmidt1970} allows
only finitely many rational pairs with both errors less than
$q^{-3/2-\varepsilon}$.  Since the errors tend to zero and $1,b,c$
are independent, this is a contradiction.
\end{proof}

\subsection{The second lower bound}

\begin{theorem}
\label{thm:second-bound}
For $k\ge6$ and $0<\alpha\le\sqrt6-2$, every $P\in\cP$ satisfies
$\cE_{k+\alpha}(P)>L_k(\alpha)$.
For $k=6$ throughout this range, and for $k\ge7$ when $\alpha<\sqrt6-2$,
convergence to $L_k(\alpha)$ requires that the $k$th differences
eventually have the form \eqref{eq:pattern}, with one pair of width
two, all others of width one and all distances between runs tending
to infinity.
\end{theorem}

\begin{proof}
The excess in \cref{lem:extra} is at least $2(d_1-d_2)$ precisely
in the stated range, since
\[
 \frac{\cC(\alpha)-3d_1-d_2}{\cC(\alpha)}
 =\frac{2-4\alpha-\alpha^2}{(1+\alpha)(2+\alpha)}.
\]
The only possible equality of these excesses is at the upper endpoint,
where \cref{lem:two-triples} rules out an approaching sequence of larger
mass for $k=6$. A repeated coefficient costs at least $2d_1$ by
\cref{lem:selection}. In the remaining case \cref{lem:selection}
gives exactly \eqref{eq:pattern}. Some width is at least two by
\cref{thm:finiteobstruction}. This costs at least $2(d_1-d_2)$
and the inter-run contribution is strictly positive by
\cref{lem:pair-bound}. A second such width or a width of at least
three incurs a further fixed positive cost. The same holds for any
bounded inter-run gap.
\end{proof}

\section{Sharpness and the change of minimizing sequences}
\label{sec:sharpness}

\subsection{Orders three, four and five}

The families of ideal PTE pairs at orders four
through six also appear in \cite[Proposition~6]{Niedbala2026}.
For the earlier work of Chen Shuwen see \cite{Chen2025} and the
priority discussion in \cite[Remark~12]{Niedbala2026}. In the notation
of part~(ii) of that proposition, the order-five parameters below are
$r=w+v+1$ and $s=w-v$.
Here the moment equations also determine which families can approach
the energy bounds.

\begin{proposition}[Classification through order five]
\label{prop:three-five}
For $k=3,4,5$ and $0<\alpha<1$,
$F(k+\alpha)=2\pi B_k(\alpha)$, and the infimum is not attained.
A sequence is minimizing exactly when, after removing monomial factors,
its $k$th differences eventually have the following form, with diameter
$N\to\infty$. List the exponents in the coordinates $x\mapsto 2x-N$,
with left endpoint $-N$ of sign $+1$. The sign alternates from run to
run, the right endpoint is $N$, and every interior pair consists
of its center plus and minus one.
\begin{center}
\begin{tabular}{@{}clll@{}}
\toprule
$k$ & $N$ & Centers in increasing order & Conditions\\
\midrule
3 & $4t+2$ & $-N/2,\ N/2$ & $t\ge1$\\
4 & $u$ & $-w,\ 0,\ w$ & $u^2-2w^2=1$\\
5 & $4s$ & $-r-s,\ -r+s,\ r-s,\ r+s$ & $r^2-5s^2=-1$\\
\bottomrule
\end{tabular}
\end{center}
All parameters are positive integers, and the displayed groups are
required to be disjoint and in the indicated order.
\end{proposition}

\begin{proof}
For unit widths the signed power sums of the interior centers through
degree $k-1$ follow successively from \cref{eq:pair-moments}. The
multiset argument of \cref{lem:cheb-perturb} gives uniqueness for
fixed $N$, hence symmetry under reflection. For odd $k$ the signs
reverse under reflection.

At order three the first moment gives the positive center $N/2$.
Its parity must be opposite to that of $N$, so $N=4t+2$. At order
four the second moment gives $N^2-2w^2=1$. At order five write the
positive centers as $a>b$. The first and third moments give
\[
 N=2(a-b),\qquad N^3=2(a^3-b^3)+6(a-b).
\]
Since $N$ is even, $a,b$ are odd. Substituting $r=(a+b)/2$,
$s=(a-b)/2$ gives $N=4s$ and $r^2-5s^2=-1$.
All other required moments vanish by symmetry. Conversely these
equations imply the moment conditions. Reduction modulo four in the
last equation gives $r$ even and $s$ odd. The order-four equation
similarly gives $u$ odd and $w$ even. Thus all exponents return to
integers on undoing the change of coordinates. Division of the signed
polynomial by $(1-z)^k$ gives a monic integer polynomial.

In the last two rows unbounded sequences are given by
\[
 u+w\sqrt2=(3+2\sqrt2)^n,\qquad
 r+s\sqrt5=(2+\sqrt5)^{2n+1}.
\]
The limits $w/u\to1/\sqrt2$ and $r/s\to\sqrt5$ show that all
inter-run gaps tend to infinity with $N$. This is immediate in the
first row. The assertions now follow from \cref{thm:prefix,cor:baseline}.
\end{proof}

Together with \cref{prop:base,cor:second-rigidity,cor:third-rigidity}
and the integer values, this proves the formulas through six.
For every $k\ge6$, \cref{cor:baseline,thm:obstruction} give the strict
inequality $F(k+\alpha)>2\pi B_k(\alpha)$ for $0<\alpha<1$.

\subsection{The interval from six to seven}

At order six, \cref{thm:obstruction} rules out an alternating pattern with all five pairs of width one. The family in~\cite[Proposition~6(iii)]{Niedbala2026} with~$d=1$ has four pairs of width one and a central pair of width two. It gives the sharp bound on an initial subinterval of~$(6,7)$.

For positive integers~$e,h$ satisfying~$e^2-3h^2=-2$ and~$h\ge11$, put
\begin{equation}
\label{eq:six-sets}
A_h=\left\{\pm h,\ \pm\frac{h-1}{2},\ \pm\frac{h+1}{2}\right\},\qquad
B_h=\left\{\pm1,\ \pm\frac{e-1}{2},\ \pm\frac{e+1}{2}\right\}.
\end{equation}
Translate both sets by~$h$ and define
\begin{equation*}
P_h(z)=\frac{\displaystyle\sum_{a\in A_h}z^{h+a}-\displaystyle\sum_{b\in B_h}z^{h+b}}{(1-z)^6}\,.
\end{equation*}

\begin{proposition}
\label{prop:six}
For~$0<\alpha\le\sqrt6-2$,
\begin{equation}
\label{eq:six-value}
\frac{F(6+\alpha)}{2\pi}=12\cC(\alpha)-8d_1(\alpha)-2d_2(\alpha)\,.
\end{equation}
The infimum is not attained. Throughout this range, a sequence in~$\cP$ is minimizing if and only if its terms eventually have the form~$z^{s_j}P_{h_j}$ with~$s_j\ge0$ and~$h_j\to\infty$.
\end{proposition}

\begin{proof}
The strict lower bound for every individual polynomial follows from~\cref{thm:obstruction,thm:second-bound}. To see that it is sharp, take
\begin{equation*}
e+h\sqrt3=(1+\sqrt3)(2+\sqrt3)^m,\qquad m\ge2\,.
\end{equation*}
These solutions start at~$(e,h)=(19,11)$ and have~$h\to\infty$. For any solution under consideration, reduction modulo four forces~$e,h$ to be odd, and squaring gives~$h+2<e<2h-1$. Thus the sets in~\cref{eq:six-sets} are disjoint and each consists of six distinct integers. Their odd moments vanish by symmetry. Their even moments through order four agree since
\begin{align*}
\sum_{a\in A_h}a^2 &=3h^2+1=e^2+3=\sum_{b\in B_h}b^2\,,\\
\sum_{a\in A_h}a^4 &=\frac{(3h^2+1)^2}{4}=\frac{(e^2+3)^2}{4}=\sum_{b\in B_h}b^4\,.
\end{align*}
Translation preserves these moment identities, so the numerator of~$P_h$ is divisible by~$(1-z)^6$ in~$\Z[z]$. Its leading coefficient is one, hence~$P_h\in\cP$. Since~$e/h\to\sqrt3$, distances between distinct runs tend to infinity. In the Fourier expansion, only the twelve diagonal terms and the interactions within the five pairs survive in the limit. This gives~\cref{eq:six-value} and proves sufficiency.

Conversely, suppose~$0<\alpha\le\sqrt6-2$. By~\cref{thm:second-bound}, the sixth differences in a minimizing sequence eventually have two positive singleton endpoints and five alternating interior pairs, exactly one of width two. Their support diameters~$N$ tend to infinity. Translate the left endpoint to zero and use the coordinates~$x\mapsto2x-N$. Write~$y_1>\cdots>y_5$ for the centers of the pairs in these coordinates. By~\cref{lem:cheb-perturb},
\begin{equation*}
y_j=N\cos(j\pi/6)+O(N^{-1})\,.
\end{equation*}
Since the centers are integers, the half-integers~$y_2-N/2$, $y_4+N/2$ and the integers~$y_3$, $y_1+y_5$ eventually vanish. Write~$N=2h$ and~$y_1=e$. The centers are now~$e,h,0,-h,-e$.

If the pair of width two has index~$r$, its coordinates are~$y_r\pm2$. Replacing~$y_r\pm1$ by these two points adds~$18(-1)^r y_r$ to the signed third moment, which vanishes with all widths one by symmetry. Thus~$y_r=0$. The second moment then gives~$3h^2+1=e^2+3$, and integrality in the original coordinates forces~$h,e$ to be odd. Undoing the change of coordinates yields~\cref{eq:six-sets} translated by~$h$, up to the initial monomial factor.
\end{proof}

\subsection{A single transition at order six}

Write
\begin{equation*}
\mathcal I_m=\{P\in\cP:\norm{(1-z)^mP}_2^2=2m\}\,.
\end{equation*}
By~\cref{thm:integer-reduction}, these are precisely the quotients associated with multiplicity-free ideal PTE pairs of size~$m$. We first separate this class at the next integer from all other competitors.

\begin{proposition}
\label{prop:outside-ideal}
For~$k\ge6$ and~$0<\alpha<1$, every~$P\in\cP\setminus\mathcal I_{k+1}$ satisfies
\begin{equation*}
\cE_{k+\alpha}(P)>L_k(\alpha)\,.
\end{equation*}
For~$k\ge7$ the infimum over this class is strictly greater than~$L_k(\alpha)$. For~$k=6$ it equals~$L_6(\alpha)$, and a sequence in this class approaches the infimum exactly when its terms eventually have the form~$z^{s_j}P_{h_j}$ of~\cref{prop:six} with~$h_j\to\infty$.
\end{proposition}

\begin{proof}
Put~$Q=(1-z)^kP$. The squared norm~$V_1(Q)$ is even and at least~$2(k+1)$, so outside~$\mathcal I_{k+1}$ the constant term in~\cref{thm:prefix} is~$a_0=V_1(Q)/2-(k+1)\ge1$. Thus~$A_{k,P}(\alpha)\ge1$.

Suppose a sequence of such polynomials satisfies~$A_{k,P}(\alpha)\to1$. The coefficients in~\cref{thm:prefix} are nonnegative integers and their weights are strictly positive. Hence~$a_0=1$ eventually and, for each fixed~$n\ge1$, $a_n=0$ eventually. By~\cref{lem:flat} the nonzero coefficients of~$Q$ eventually form the alternating pattern of~$2k$ unit signs with all interior widths at most two.

At least one interior pair has width greater than one by~\cref{thm:finiteobstruction}. In~\cref{lem:pair-bound} this costs at least~$2(d_1-d_2)$. Since the energy approaches~$L_k(\alpha)$, strict decrease of~$d_j$ forces exactly one pair of width two and all others of width one. The distances between distinct runs tend to infinity by the same matching estimate. This excludes a constant sequence, and for~$k\ge7$ it contradicts~\cref{thm:obstruction}.

For~$k=6$ the same pattern approaches~$L_6(\beta)$ for every fixed~$0<\beta<1$ by the Fourier formula. Applying~\cref{prop:six} at~$\beta=1/4$ gives the asserted form. Conversely the Pell sequence there has limiting energy~$L_6(\alpha)$ for all~$0<\alpha<1$. Its seventh differences eventually have squared norm~$16$, since the isolated central pair of width two contributes four unit jumps and the other six runs contribute two each.
\end{proof}

\begin{theorem}[Transition at order six]
\label{thm:transition}
There is a unique algebraic number~$\alpha_c$ in~$(\sqrt6-2,0.785784)$ such that
\begin{equation}
\label{eq:six-envelope}
\frac{F(6+\alpha)}{2\pi}
=\begin{cases}
 L_6(\alpha),&0<\alpha\le\alpha_c,\\
 \displaystyle\inf_{P\in\mathcal I_7}\cE_{6+\alpha}(P)<L_6(\alpha),&\alpha_c<\alpha<1\,.
\end{cases}
\end{equation}
For~$0<\alpha<\alpha_c$ the infimum is not attained and the minimizing sequences are exactly those of~\cref{prop:six}. For~$\alpha_c<\alpha<1$ every minimizing sequence eventually lies in~$\mathcal I_7$. At~$\alpha_c$ both classes admit minimizing sequences, and~$F$ is not differentiable at~$6+\alpha_c$.
\end{theorem}

\begin{proof}
For any~$k\ge6$ with~$\mathcal I_{k+1}\ne\varnothing$, put
\begin{equation*}
J_k(\alpha)=\inf_{P\in\mathcal I_{k+1}}A_{k,P}(\alpha)\,.
\end{equation*}
This function is continuous. Indeed, the compact minimum argument of~\cref{prop:compact-envelope} applies to the restricted family. At a given parameter, use the energy of a fixed member plus one as the bound in~\cref{lem:uniform-mass}, shrinking the neighborhood if necessary. Take the closure of the gap vectors only for members of this family. Division by~$\cC(\alpha)$ makes the cluster energies, $B_k$ and~$d_1-d_2$ rational over~$\Q$. Thus at each parameter some rational function agrees with~$J_k$ there and majorizes it on a neighborhood.

Here~$a_0=0$, so~\cref{thm:monotonicity} gives
\begin{equation}
\label{eq:ideal-decay}
J_k(\beta)\le
\frac{(1-\beta)(3+\alpha)}{(3+\beta)(1-\alpha)}J_k(\alpha)
\qquad(0<\alpha<\beta<1)\,.
\end{equation}
Thus~$J_k$ tends to zero at one and strictly decreases wherever positive. By~\cref{thm:finiteobstruction,thm:second-bound} it is at least one at~$\sqrt6-2$. For~$k=6$ the inequality is strict, since equality would give a minimizing sequence in~$\mathcal I_7$ at that parameter, contrary to the Pell classification in~\cref{prop:six}.

By~\cref{prop:outside-ideal}, $A_6(\alpha)=\min\{1,J_6(\alpha)\}$. To bound the unique solution of~$J_6(\alpha_c)=1$ from above, take the quotient~$P$ for~$A_7,B_7$ in~\cref{eq:large-pte} and write~$q_i=\I_{A_7}(i)-\I_{B_7}(i)$. Since~$\cE_{6+4/5}(P)=\cE_{-1/5}(q)$, the Fourier formula gives
\begin{equation*}
\frac{\cE_{6+4/5}(P)}{\cC(4/5)}
=\frac23\left(14+2\sum_{0\le i<j\le102}q_i q_j
\prod_{\ell=1}^{j-i}\frac{5\ell-4}{5\ell-1}\right)
<\frac{83}{10}<\frac{176}{21}=\frac{L_6(4/5)}{\cC(4/5)}\,.
\end{equation*}
The first inequality follows by computing the successive products through index~$102$ and summing over the fourteen nonzero sites. For the sharper bound in the statement let $a=785784/10^6$.
The same rational calculation gives
\[
 \frac{\cE_{6+a}(P)-L_6(a)}{\cC(a)}<-\frac{2}{10^6}.
\]
Indeed, replace the factor $2/3$ by $a/(2(2a-1))$ and each product
factor by $(\ell-a)/(\ell-1+a)$. Both comparisons are reproduced in
\path{anc/verify_intervals.py}. They bound $\alpha_c$ from above
without assuming that this particular pair is optimal.
This proves~\cref{eq:six-envelope}. The claims on minimizing sequences follow from the strict separation of the two infima off~$\alpha_c$ and~\cref{prop:outside-ideal}. At the crossing, both infima have the same value, so a minimizing sequence from either class works.

Finally~$A_6$ has left derivative zero at~$\alpha_c$, while~\cref{eq:ideal-decay} gives
\begin{equation*}
(A_6)'_+(\alpha_c)\le-\frac{4}{(1-\alpha_c)(3+\alpha_c)}<0\,.
\end{equation*}
The one-sided derivatives exist by~\cref{thm:regularity}. Since the normalization has a smooth positive denominator, $F$ is not differentiable at~$6+\alpha_c$, and~\cref{thm:regularity} implies algebraicity.
\end{proof}

\begin{corollary}[Higher orders]
\label{cor:higher-crossing}
Let~$k\ge7$. If~$\mathcal I_{k+1}=\varnothing$, then~$F(k+\alpha)>2\pi L_k(\alpha)$ throughout~$0<\alpha<1$. Otherwise there is a unique algebraic~$\alpha_k\in[\sqrt6-2,1)$ at which equality holds. The difference~$F(k+\alpha)-2\pi L_k(\alpha)$ is positive below~$\alpha_k$ and negative above it. For~$\alpha_k\le\alpha<1$ every minimizing sequence eventually lies in~$\mathcal I_{k+1}$.
\end{corollary}

\begin{proof}
Apply~\cref{prop:outside-ideal} and, when~$\mathcal I_{k+1}\ne\varnothing$, use~\cref{eq:ideal-decay} at the unique solution of~$J_k(\alpha_k)=1$. In the compact representation of~$J_k$, a rational function realizing the minimum at~$\alpha_k$ cannot be identically one, since it majorizes~$J_k$ on a neighborhood and~$J_k>1$ to the left. Its equality to one at~$\alpha_k$ therefore proves algebraicity.
\end{proof}

\subsection{Maxima and minima in the explicit range}

\begin{corollary}[Five strict local maxima]
\label{cor:three-maxima}
Each of the integers $2,3,4,5,6$ is a strict local maximum of $F$.
For each $2\le k\le5$ there is exactly one critical point in
$(k,k+1)$, a strict minimum. There is also exactly one critical point
in $(6,6+\alpha_c)$, a strict minimum lying in $(6,6+2/5)$.
\end{corollary}

\begin{proof}
The formulas in \cref{thm:main-intervals} give
\[
 F'_-(k)=2\pi(k+2)\quad(2\le k\le6),\qquad
 F'_+(k)=4\pi(1-k)\quad(2\le k\le5),\qquad F'_+(6)=-18\pi.
\]
Here $d_1'(0)=1$ and $d_2'(0)=1/2$.
For $2\le k\le5$ the logarithmic derivative on the interval is
\[
 \psi(\alpha+1/2)-\psi(\alpha+1)+2\log2
 +\frac1{k+\alpha}-\frac1{1+\alpha}.
\]
It is strictly increasing by the trigamma inequality in
\cref{prop:shape} and changes sign between the endpoints.

For $k=6$ put $D=(1+\alpha)(2+\alpha)$. Substituting $d_1,d_2$
in \cref{eq:six-value} gives $L_6=6\cC(\alpha)(1+2/D)$,
as in \cref{eq:main-six}. Its logarithmic derivative is
\[
 2\psi(1+2\alpha)-2\psi(1+\alpha)
 -\frac{2}{D+2}\left(\frac1{1+\alpha}+\frac1{2+\alpha}\right).
\]
The digamma difference increases by duplication as above, and the
subtracted positive term decreases. At zero the expression is $-3/4$.
At $\alpha=2/5<\sqrt6-2$ the first two terms of the series
$\sum_{n\ge1}2\alpha/((n+\alpha)(n+2\alpha))$ for the digamma
difference sum to $55/126$, greater than the subtracted term
$2375/5628$. This proves the last assertion.
\end{proof}

\subsection{Minimizers for large degree bounds}

For~$3\le k\le6$ let~$\mathcal D_k$ be the set of diameters~$N$ occurring in~\cref{eq:pair-moments} with all widths one, except that~$w_3=2$ for~$k=6$. Use the original integer exponents with minimum zero and choose the signs so that the leading coefficient is~$(-1)^k$. Write~$P_{k,N}$ for any quotient obtained by dividing such a polynomial by~$(1-z)^k$.

\begin{proposition}
\label{prop:eventual-degree}
Fix~$3\le k\le6$ and~$0<\alpha<1$, with~$\alpha<\alpha_c$ if~$k=6$. For every sufficiently large degree bound~$n$, let
\begin{equation*}
N=\max\{D\in\mathcal D_k:D\le n+k\}\,.
\end{equation*}
Then~$P_{k,N}$ is unique and the minimizers for~$F_n(k+\alpha)$ are exactly~$z^sP_{k,N}$ with~$0\le s\le n+k-N$. For~$3\le k\le5$ the degree threshold can be chosen independently of~$\alpha\in(0,1)$. For~$k=6$ it is uniform on $0<\alpha\le\alpha_c-\varepsilon$ for each fixed $0<\varepsilon<\alpha_c$. Moreover, for some~$K_{k,\alpha}>0$,
\begin{equation}
\label{eq:eventual-error}
\frac{F_n(k+\alpha)-F(k+\alpha)}{2\pi}
=K_{k,\alpha}N^{-1-2\alpha}+O_{k,\alpha}(N^{-3-2\alpha})\,.
\end{equation}
\end{proposition}

\begin{proof}
By~\cref{prop:three-five,prop:six,thm:transition}, $\mathcal D_k$ is unbounded and for fixed~$\alpha$ any sequence of finite-degree minimizers with degree bounds tending to infinity eventually has the prescribed widths and diameters tending to infinity.

For~$k\le5$ allow~$\alpha$ to vary with~$n$. Choose competitors of the prescribed form within the degree bounds whose least distance between successive runs is~$H+1\to\infty$. By the matching in~\cref{lem:pair-bound} their coefficients~$a_r$ vanish for~$r<H$ and are at most~$k^2$, the number of opposite-sign pairs. For the weights~$u_r=(1-\alpha)_r/(3+\alpha)_r$ and fixed~$\ell\le H$,
\begin{equation*}
\sum_{r\ge H}\frac{u_r}{u_\ell}
\le\sum_{r\ge H}\frac{(\ell+1)(\ell+2)}{(r+1)(r+2)}
=\frac{(\ell+1)(\ell+2)}{H+1}\,.
\end{equation*}
Indeed each factor in the ratio is largest at~$\alpha=0$. By~\cref{eq:moment-series}, $a_\ell$ for a minimizer is at most~$k^2$ times this bound and hence eventually zero. As in the proof of~\cref{cor:baseline}, vanishing at every fixed index forces the prescribed pattern and diverging gaps.

For $k=6$ the corresponding competitors have $a_0=1$ and
$a_r=0$ for $1\le r<H$, with the same tail bound. Thus their
normalized error is at most $1+o(1)$ uniformly. The class
$\mathcal I_7$ has normalized error at least
$J_6(\alpha_c-\varepsilon)>1$ on the indicated range.
It follows that $a_0=1$ eventually for minimizers and the same
tail comparison gives $a_\ell=0$ eventually for every fixed $\ell\ge1$.
The argument of \cref{prop:outside-ideal} gives the required widths,
central placement and diverging gaps.

By~\cref{lem:cheb-perturb} two configurations at the same diameter have integer centers differing by~$O_k(N^{-1})$, so they coincide for large~$N$. Put~$p=1+2\alpha$ and~$x_j=(1+\cos(j\pi/k))/2$. Each original site in run~$j$ has the form~$Nx_j+b+O_k(N^{-1})$, where the offsets~$b$ are~$\pm w_j/2$ in a pair and zero at either endpoint. By~\cref{eq:kernel-integral} and Stirling's formula, uniformly for~$0<\alpha<1$,
\begin{equation*}
d_h=\frac{\Gamma(p)\sin(\pi\alpha)}{\pi}h^{-p}\bigl(1+O(h^{-2})\bigr)\,.
\end{equation*}
The term of relative order~$h^{-1}$ vanishes because the shifts in~$\Gamma(h-\alpha)/\Gamma(h+1+\alpha)$ sum to one. For each pair of distinct runs the terms of order~$N^{-p-1}$ in their interaction cancel, since the offsets in either run sum to zero. The diagonal and within-run terms give~$F(k+\alpha)/(2\pi)$. Thus the excess energy at diameter~$N$ equals
\begin{equation*}
K_{k,\alpha}N^{-p}+O_k\bigl(\sin(\pi\alpha)N^{-p-2}\bigr),\qquad
K_{k,\alpha}=\frac{2\Gamma(p)\sin(\pi\alpha)}{\pi}
\sum_{0\le i<j\le k}\frac{(-1)^{i+j+1}m_i m_j}{(x_i-x_j)^p}\,,
\end{equation*}
where~$m_0=m_k=1$ and~$m_i=2$ otherwise. The matching in~\cref{lem:pair-bound} pairs each negative summand, counted with multiplicity, with a positive one at strictly smaller distance. The sum is therefore bounded away from zero on~$1\le p\le3$. Since~$N^{-p}-(N+1)^{-p}\ge(N+1)^{-p-1}$, the energy strictly decreases along all sufficiently large admissible diameters, uniformly in~$\alpha$. The largest allowed diameter gives the minimum, and the quotient has degree~$N-k$ before multiplication by a monomial.
\end{proof}

\section{General bounds and lifting operations}
\label{sec:bounds}

\subsection{A quadratic upper bound}

\begin{proposition}[Subset counting]
\label{prop:quadratic}
For every $m\ge1$, one has $\cM_m\le m(m-1)+2$.
\end{proposition}

\begin{proof}
Put $s=m(m-1)/2+1$ and consider all $s$-element subsets of
$\{1,\ldots,H\}$.  There are $\binom Hs\asymp_mH^s$ such subsets.
The vector of power sums of orders $1,\ldots,m-1$ takes at most
\[
\prod_{r=1}^{m-1}(sH^r+1)=O_m(H^{s-1})
\]
values.  For sufficiently large $H$, two distinct subsets have the
same vector.  Deleting their common elements gives two nonempty disjoint
sets of equal cardinality at most $s$, with the same moments through
order $m-1$, including order zero.  Their signed incidence polynomial
has squared norm at most $2s$ and is divisible by $(1-z)^m$.
Its sign can be chosen to meet the leading coefficient condition.
\end{proof}

This is the classical pigeonhole construction for equal power sums.
Starting with subsets makes the resulting coefficients have absolute
value one; a bound on the cardinality of a multiset alone would not
give the same squared-norm estimate.  For comparison, Prouhet's binary
construction
\[
\prod_{r=0}^{m-1}(1-z^{2^r})
\]
has $2^m$ coefficients of absolute value one.  Combining these two
constructions proves \cref{eq:main-integer-bounds} and completes
\cref{thm:main-integer}.

\subsection{Dilation and adjacent parameter values}

Multiplication by a long Dirichlet polynomial raises the parameter by
one and asymptotically doubles the energy.  Dilating the exponents of an
integer extremizer gives a second comparison, which retains the factor
$\cC(\alpha)$.

\begin{proposition}[Dirichlet lifting]
\label{prop:lifting}
For every $\lambda>0$ and integer $r\ge0$,
\begin{equation}
\label{eq:lifting}
F(\lambda+1)\le2F(\lambda),\qquad
F(\lambda+r)\le2^rF(\lambda).
\end{equation}
\end{proposition}

\begin{proof}
For a fixed monic integer $P$, the polynomial $PD_N$ is admissible and
\[
\cE_{\lambda+1}(PD_N)
=\frac1{2\pi}\int_{-\pi}^{\pi}
|1-e^{i\theta}|^{2\lambda}|P(e^{i\theta})|^2
\bigl(2-2\cos((N+1)\theta)\bigr)\dd\theta.
\]
The Riemann--Lebesgue lemma gives the limit $2\cE_\lambda(P)$.
Take the infimum over $P$ and iterate.
\end{proof}

\begin{theorem}[Interpolation from integer extrema]
\label{thm:interpolation}
For every integer $k\ge1$ and $0<\alpha<1$,
\begin{equation}
\label{eq:interpolation}
\frac{\cC(\alpha)}2F(k+1)
\le F(k+\alpha)\le\cC(\alpha)F(k).
\end{equation}
Consequently,
\begin{equation}
\label{eq:global-growth}
2\pi(k+1)\cC(\alpha)\le F(k+\alpha)
\le2\pi\cC(\alpha)\min\{2^k,k(k-1)+2\}.
\end{equation}
In particular $F(\lambda)=\Omega(\lambda)$ and $F(\lambda)=O(\lambda^2)$
as $\lambda\to\infty$.
\end{theorem}

\begin{proof}
For $Q=(1-z)^kP$, \cref{eq:difference-energy} gives
\[
\cE_{k+\alpha}(P)
=\sum_{h\ge1}d_h\norm{(1-z^h)Q}_2^2.
\]
Each polynomial in the sum is admissible at order $k+1$, so its
squared norm is at least $\cM_{k+1}$.  Summing and using
\cref{eq:kernel-sum} proves the lower bound.
For the upper bound, choose a minimizer $Q_k$ for $\cM_k$ and, for positive
integers $L$, put
\[
P_L(z)=Q_k(z^L)/(1-z)^k.
\]
This is a monic integer polynomial.  Its energy equals
$\cE_\alpha(Q_k(z^L))$, whose nonconstant Fourier interactions tend
to zero as $L\to\infty$.  The limit is
$\cC(\alpha)\norm{Q_k}_2^2=\cC(\alpha)\cM_k$.
The remaining assertions follow from the integer bounds and
$1\le\cC(\alpha)\le2$ on $[0,1]$.  The latter follows either by the
gamma formula or by differentiating it: $\psi$ is increasing and
$\cC(0)=1$, $\cC(1)=2$.
\end{proof}

\section{Dirichlet products and their limitations}
\label{sec:products}

\subsection{An exact two-factor optimization}

The first three interval formulas lead to Dirichlet products as
natural candidates at higher parameters.  We first optimize the
two-factor case, then compare these products with the higher-order
minimizers and identify
intervals where these products are suboptimal.

For $\lambda=k+\alpha$, $k\ge1$ and $0<\alpha<1$, a Dirichlet product
with positive integer lengths $L_1,\ldots,L_k$ is
\begin{equation}
\label{eq:product-definition}
P_{L_1,\ldots,L_k}(z)=\prod_{i=1}^kD_{L_i-1}(z).
\end{equation}
It has degree $\sum_i(L_i-1)$, and
\begin{equation}
\label{eq:product-energy}
\cE_{k+\alpha}(P_{L_1,\ldots,L_k})
=\cE_\alpha\left(\prod_{i=1}^k(1-z^{L_i})\right).
\end{equation}

\begin{theorem}[Two-factor minimum at a degree bound]
\label{thm:two-products}
Let $0<\alpha<1$ and $N\ge1$.  Put
$M=\floor{(N+1)/2}$.  Among the positive integer pairs $a,b$ with
$a+b-2\le N$, the unique unordered minimizing pair for
$I_\alpha(a,b)$ is $\{M,M+1\}$.
\end{theorem}

\begin{proof}
For $a<b$, write $s=a+b$ and $h=b-a$.  Formula \eqref{eq:Iab} becomes
\[
I_\alpha(a,b)=4c_0-2d_s-2d_h
+4d_{(s-h)/2}+4d_{(s+h)/2}.
\]
For fixed $s$, increasing the positive difference $h$ increases
$-2d_h$; the sum of the last two terms also increases by convexity.
Thus the best non-diagonal pair for total length $2m+1$ is $(m,m+1)$,
and that for total length $2m+2$ is $(m,m+2)$.  With
$\delta_j=d_j-d_{j+1}$,
\begin{equation}
\label{eq:even-odd}
I_\alpha(m,m+2)-I_\alpha(m,m+1)
=2(\delta_1+\delta_{2m+1}-2\delta_{m+1})>0
\end{equation}
by strict convexity of $\delta$.

If $f_m=I_\alpha(m,m+1)$, direct subtraction gives
\[
f_{m+1}-f_m
=2(\delta_{2m+1}+\delta_{2m+2})
-4(\delta_m+\delta_{m+1})<0.
\]
It remains to exclude diagonal pairs.  For $m\ge2$,
\[
I_\alpha(m,m)-I_\alpha(m-1,m)
=2(c_0+\delta_{2m-1}+d_1-2\delta_{m-1})>0,
\]
because $\delta_{m-1}<d_1<c_0$.  Finally,
\[
I_\alpha(1,1)-I_\alpha(1,2)
=2c_0+6(d_1-d_2)+2d_3>0.
\]
The latter comparison is feasible since $N\ge1$.
Thus the largest admissible adjacent pair is the unique unordered
minimizer.
\end{proof}

\begin{theorem}[The finite-degree third interval]
\label{thm:third-degree}
For $0<\alpha<1$ and $N\ge5$, the formula and complete minimizer
classification in \cref{eq:main-degree-third} hold.
With $M=\floor{(N+1)/2}$,
\begin{equation}
\label{eq:third-error}
F_N(2+\alpha)-F(2+\alpha)
=2\pi(4d_M+4d_{M+1}-2d_{2M+1}).
\end{equation}
Writing $p=2\alpha+1$ and
$A_\alpha=\Gamma(2\alpha+1)\sin(\pi\alpha)/\pi$, the error is
asymptotic to
\begin{equation}
\label{eq:third-error-asymptotic}
2\pi A_\alpha(8-2^{-2\alpha})M^{-2\alpha-1}.
\end{equation}
\end{theorem}

\begin{proof}
By \cref{thm:two-products}, the best mass-two candidate is
$D_{M-1}D_M$.  Since $M\ge3$ and the adjacent-pair energy decreases,
\[
I_\alpha(M,M+1)-T_\alpha
\le4d_3+4d_4-2d_7<4d_3+4d_4
=\frac{28}{\alpha+4}d_3.
\]
The gap from \cref{eq:T-gap} satisfies $g_\alpha=6d_3/\alpha$.
Moreover
\[
\frac{28d_3/(\alpha+4)}{g_\alpha}
=\frac{14\alpha}{3(\alpha+4)}<1
\quad(0<\alpha<1).
\]
Thus every polynomial with positive mass at least three in its second
difference has strictly larger energy, by \cref{lem:two-moments}.
All minimizers have mass two and are classified by
\cref{thm:two-products}.  Their monomial shifts are exactly those
allowed by the degree bound.  Formula \eqref{eq:third-error} is immediate;
the gamma-ratio asymptotic $d_n\sim A_\alpha n^{-p}$ gives
\cref{eq:third-error-asymptotic}.
\end{proof}

\subsection{Separated clusters of exponents}

\begin{proposition}[A product limit]
\label{prop:product-limit}
Fix $0<\alpha<1$, positive integers $u_1,\ldots,u_k$ and integers
$v_1,\ldots,v_k$.  Put $L_i(t)=u_it+v_i$ and, for
$S\subseteq\{1,\ldots,k\}$, write
\[
U_S=\sum_{i\in S}u_i,\quad V_S=\sum_{i\in S}v_i,
\quad\varepsilon_S=(-1)^{|S|}.
\]
As $t\to\infty$ through integers for which all lengths are positive,
\begin{equation}
\label{eq:product-limit}
\cE_{k+\alpha}(P_{L_1(t),\ldots,L_k(t)})
\longrightarrow
\sum_{\substack{S,T\subseteq\{1,\ldots,k\}\\U_S=U_T}}
\varepsilon_S\varepsilon_Tc_{V_S-V_T}(\alpha).
\end{equation}
\end{proposition}

\begin{proof}
Expand the binomial product as
$\sum_S\varepsilon_Sz^{U_St+V_S}$ and insert it into the Fourier
quadratic form.  Terms with $U_S\ne U_T$ tend to zero, while those
with $U_S=U_T$ remain constant.
\end{proof}

For example, the lengths $(t,t+1,2t+1)$ give
\[
(1-z^t)(1-z^{t+1})(1-z^{2t+1})
=1-z^t-z^{t+1}+z^{3t+1}+z^{3t+2}-z^{4t+2}.
\]
There are two isolated coefficients and two adjacent two-term clusters.
By \cref{prop:three-five} this construction gives the exact value
\begin{equation}
\label{eq:fourth-upper}
F(3+\alpha)=2\pi(6c_0+4c_1)
=4\pi\frac{\alpha+3}{\alpha+1}\cC(\alpha).
\end{equation}
In particular $F(7/2)=112/3<12\pi=F(3)$.

\subsection{A Pell construction on the fifth interval}

\begin{theorem}[An eight-term Pell construction]
\label{thm:pell-upper}
For every $0<\alpha<1$,
\begin{equation}
\label{eq:pell-upper}
F(4+\alpha)=
2\pi\bigl(8c_0(\alpha)+6c_1(\alpha)\bigr)
=4\pi\frac{\alpha+4}{\alpha+1}\cC(\alpha).
\end{equation}
More precisely, let
\[
u_n+w_n\sqrt2=(3+2\sqrt2)^n,\qquad n\ge2,
\]
and put
\begin{align*}
A_n&=\left\{0,\frac{u_n-1}{2},\frac{u_n+1}{2},u_n\right\},\\
B_n&=\left\{\frac{u_n-w_n-1}{2},\frac{u_n-w_n+1}{2},
             \frac{u_n+w_n-1}{2},\frac{u_n+w_n+1}{2}\right\}.
\end{align*}
The polynomials
\[
Q_n(z)=\sum_{a\in A_n}z^a-\sum_{b\in B_n}z^b,
\qquad P_n(z)=\frac{Q_n(z)}{(1-z)^4}
\]
are well defined, $P_n$ is monic with integer coefficients and degree
$u_n-4$, and
\begin{equation}
\label{eq:pell-limit}
\lim_{n\to\infty}\cE_{4+\alpha}(P_n)
=8c_0(\alpha)+6c_1(\alpha).
\end{equation}
\end{theorem}

\begin{proof}
In the coordinates $x\mapsto 2x-u_n$ the two sets become
\[
\{-u_n,-1,1,u_n\},\qquad
\{-w_n-1,-w_n+1,w_n-1,w_n+1\}.
\]
Since $u_n^2-2w_n^2=1$, these are exactly the configurations at
order four in \cref{prop:three-five}. They are disjoint for $n\ge2$,
since $w_n\ge12$ and $u_n-w_n>1$.
The fourth-moment difference in the original coordinates is
\[
\sum_{a\in A_n}a^4-\sum_{b\in B_n}b^4
=\frac{w_n^2(w_n^2-4)}4>0.
\]
The order of vanishing is therefore exactly four.
The degree and limit follow from \cref{prop:three-five}.
\end{proof}

The first two pairs are
\[
(A_2,B_2)=(\{0,8,9,17\},\{2,3,14,15\}),\qquad
(A_3,B_3)=(\{0,49,50,99\},\{14,15,84,85\}).
\]
Their quotient degrees are $13$ and $95$.  The first quotient is $D_1D_2D_4D_6$. None of the subsequent
quotients is a product of four Dirichlet polynomials.

\begin{corollary}[Nonproduct members of the Pell family]
\label{cor:pell-nonproduct}
For $n\ge3$, the polynomial $P_n$ in \cref{thm:pell-upper} is not a
product of four Dirichlet polynomials.
\end{corollary}

\begin{proof}
Put $u=u_n$, $w=w_n$ and $a=(u-w-1)/2$.
The first negative terms of $Q_n$ occur at $a,a+1$.
If $Q_n$ were a product of four binomials, these would force its first
lengths to be $a,a+1$.  The vanishing coefficient at $2a+1$ then forces
the third length to be $2a+1$.  The fourth length is determined by
the total degree as $d=2w-u$.
For $u>17$, the Pell identity gives
\[
2a+1<d<3a+1<(u-1)/2.
\]
Indeed $3w>2u$ follows from $9w^2-4u^2=(u^2-9)/2>0$, and the middle
inequality follows from
\[
(5u-1)^2-49w^2=(u-17)(u-3)/2>0.
\]
The first three factors have their next nonzero term at $3a+1$.
Multiplication by $1-z^d$ therefore produces coefficient $-1$ at
exponent $d$, where $Q_n$ has coefficient zero.  This is impossible.
\end{proof}

Two special values are
\begin{equation}
\label{eq:pell-special}
F(9/2)=48,\qquad
\frac{F(17/4)}{2\pi}=\frac{34}{5}\cC(1/4).
\end{equation}

By \cref{prop:three-five,cor:pell-nonproduct}, at each fixed
$0<\alpha<1$ the infimum of $2\pi\cE_{4+\alpha}$ over four-factor Dirichlet products is
strictly greater than $F(4+\alpha)$. Indeed, a sequence of products
approaching the unrestricted value would have to belong eventually
to the displayed Pell family up to shifts. Every positive integer
solution of $u^2-2w^2=1$ occurs among the powers of $3+2\sqrt2$.
To see this, multiply $u+w\sqrt2>1$ by a suitable integral power of
$3-2\sqrt2$ to place it in $[1,3+2\sqrt2)$. The only norm-one
element of $\Z[\sqrt2]$ in that interval is one, since the coefficient
of $\sqrt2$ is then a nonnegative integer less than two and cannot
equal one. The classification and nonproduct conclusion thus apply
to the whole sequence.

\subsection{Persistence of arithmetic obstructions}
\label{subsec:product-obstructions}

Let
\[
\mathcal B_m=\left\{\prod_{i=1}^m(1-z^{L_i}):
L_1,\ldots,L_m\ge1\right\}.
\]
Repeated lengths are allowed and the degrees are unrestricted.
The coefficient-length results of Maltby \cite{Maltby1997}, recorded
explicitly in \cite[p.~39]{Cipu2004}, give
\begin{equation}
\label{eq:pure-lower}
\min_{Q\in\mathcal B_7}\norm{Q}_1=16,\qquad
\min_{Q\in\mathcal B_9}\norm{Q}_1=20,\qquad
\min_{Q\in\mathcal B_{10}}\norm{Q}_1=24.
\end{equation}
These are also the minima of $\norm{Q}_2^2$.  Integrality gives the
lower bounds, and the respective length vectors
\[
(1,2,3,4,5,7,11),\quad
(1,2,3,4,5,7,9,11,13),\quad
(1,2,3,4,5,7,9,11,13,17)
\]
in \cite[Table~1]{Cipu2004} attain them by direct expansion.
Thus pure products have strict squared-norm gaps above
$\cM_7=14$, $\cM_9=18$ and $\cM_{10}=20$.

\begin{theorem}[Exclusion of Dirichlet products on three intervals]
\label{thm:all-products}
For every fixed $4<\lambda<7$ with $\lambda\notin\Z$,
\[
 \inf_{\substack{r\ge0,\ s\ge0\\L_1,\ldots,L_r\ge2}}
 \cE_\lambda\left(z^s\prod_{j=1}^rD_{L_j-1}\right)
 >\frac{F(\lambda)}{2\pi}.
\]
\end{theorem}

\begin{proof}
Suppose a sequence of products approaches the unrestricted infimum.
Drop the monomial shifts, put $k=\floor\lambda$ and $Q=(1-z)^kP$.
For $k=6$, first consider terms in $\mathcal I_7$.
If $r\le7$, padding the product with factors $D_0$ gives
$(1-z)^7P\in\mathcal B_7$, impossible by \cref{eq:pure-lower}.
If $r>7$, the first two coefficients of $(1-z)^7P$ are $1,r-7$.
This contradicts \cref{lem:selection}, since the norm condition
forces exactly fourteen unit signs in \eqref{eq:pattern} at order seven.
Thus the products lie outside $\mathcal I_7$, and
\cref{prop:outside-ideal,thm:transition} force the order-six Pell family
whenever such a sequence is possible. For $k=4,5$ use \cref{prop:three-five}.

In all cases the first nonconstant term of $Q$ has exponent $a\to\infty$.
Its coefficient at exponent one is $r-k$, so eventually $r=k$.
Thus $Q$ is a product of $k$ binomials. For $k=4$ this is impossible
by \cref{cor:pell-nonproduct} and the description of the Pell solutions
above. For $k=5,6$, let $N$ be the degree of $Q$ and $b$ the first
exponent of its second interior pair. By \cref{lem:cheb-perturb},
\[
 \frac aN\longrightarrow x=\frac{1-\cos(\pi/k)}2,\qquad
 \frac bN\longrightarrow y=\frac{1-\cos(2\pi/k)}2.
\]
In both cases $3x<y<4x$. Since the first terms after $1$ are
$-z^a-z^{a+1}$, the two shortest lengths are $a,a+1$. Their product
has a positive term at $2a+1<b$, forcing the third length $2a+1$.
The next terms in the three-factor product are
$z^{3a+1}+z^{3a+2}$, still below $b$, so the next two lengths must
be $3a+1,3a+2$. At each step the coefficient at the shortest
remaining length decreases by its multiplicity, which justifies
these deductions even when equal lengths are allowed.

For $k=5$ the sum of these five lengths divided by $N$ tends to
$10x<1$, contrary to the degree. For $k=6$ the sixth length divided by
$N$ tends to $1-10x>y$. After multiplication by the fourth and fifth
factors, the coefficients from $3a+3$ to $4a$ are zero.
Since $3a+2<b<4a$ eventually, the sixth factor cannot produce the
required positive coefficient at $b$.
\end{proof}

\begin{lemma}[Comparison with the coefficient norm]
\label{lem:norm-comparison}
For $-1/2<\beta<1$ and every real-coefficient polynomial $Q$,
\begin{equation}
\label{eq:norm-comparison}
\left|\frac{\cE_\beta(Q)}{\cC(\beta)}-\norm{Q}_2^2\right|
\le\frac{|\beta|}{1+\beta}
\bigl(\norm{Q}_1^2-\norm{Q}_2^2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The Fourier recurrence in \cref{lem:fourier} shows that
\[
\frac{|c_j(\beta)|}{\cC(\beta)}\le
\frac{|\beta|}{1+\beta}\qquad(j\ge1),
\]
since the successive absolute ratios are
$(j-\beta)/(j+\beta+1)<1$ when $\beta\ne0$.
At zero all off-diagonal coefficients vanish.  Sum the absolute
off-diagonal terms of the quadratic form, using
$\sum_{i\ne j}|b_i b_j|=\norm{Q}_1^2-\norm{Q}_2^2$.
\end{proof}

\begin{theorem}[Persistence of a pure-product gap]
\label{thm:gap-persistence}
Suppose $Q_*=(1-z)^mP_*$ with $P_*\in\cP$, and put
$h=\norm{Q_*}_2^2$, $L=\norm{Q_*}_1$.
Assume $\norm{Q}_2^2\ge G>h$ for every $Q\in\mathcal B_m$.
If
\begin{equation}
\label{eq:elementary-gap-radius}
0<\delta<\min\left\{\frac12,
\frac{G-h}{4^m+L^2-2h}\right\},
\end{equation}
then, for $|\lambda-m|\le\delta$ and $k=\floor\lambda$,
\begin{equation}
\label{eq:strict-separation}
\cE_\lambda(P_*)<
\inf_{\substack{s\ge0,\ L_1,\ldots,L_k\ge1}}
\cE_\lambda\left(z^s\prod_{i=1}^kD_{L_i-1}\right).
\end{equation}
\end{theorem}

\begin{proof}
Write $\beta=\lambda-m$ and $r=|\beta|/(1+\beta)$.
Every $Q\in\mathcal B_m$ has $\norm{Q}_1\le2^m$.  Hence
\cref{lem:norm-comparison} gives
\[
\frac{\cE_\beta(Q)}{\cC(\beta)}\ge G-r(4^m-G),
\qquad
\frac{\cE_\beta(Q_*)}{\cC(\beta)}\le h+r(L^2-h).
\]
The difference is at least
$(G-h)-r(4^m+L^2-G-h)$, uniformly in $Q$.
It is strictly positive by \cref{eq:elementary-gap-radius} and
$r\le\delta/(1-\delta)$.
If $\lambda\ge m$, then $k=m$ and
\[
(1-z)^m\prod_{i=1}^kD_{L_i-1}=\prod_{i=1}^m(1-z^{L_i})
\in\mathcal B_m.
\]
If $\lambda<m$, then $k=m-1$ and an additional factor $1-z$
gives an element of the same class.  Finally,
$\cE_{m+\beta}(P)=\cE_\beta((1-z)^mP)$, and monomial factors
do not affect either energy.
\end{proof}

\subsection{Explicit intervals of uniform product suboptimality}

Bounding the interactions separately on the positive and negative
supports gives larger exclusion intervals.  Fix $0<\delta<1/2$ and define
\begin{align}
\rho_\delta(1)&=\frac{\delta}{1-\delta},&
\rho_\delta(j+1)&=\rho_\delta(j)
\frac{j+\delta}{j+1-\delta},\label{eq:rho}\\
H_\delta(p)&=\sum_{j=1}^{p}\rho_\delta(\lceil j/2\rceil),&
H_\delta(0)&=0.\label{eq:row-sum}
\end{align}
The Fourier formula implies
\begin{equation}
\label{eq:rho-majorant}
\frac{|c_j(\beta)|}{\cC(\beta)}\le\rho_\delta(j)
\qquad(|\beta|\le\delta,\ j\ge1).
\end{equation}
For negative $\beta$, each factor is bounded by its value at
$\beta=-\delta$.  For nonnegative $\beta$ the left side is at most
$\beta/j\le\delta/j\le\rho_\delta(j)$.

\begin{lemma}[A sparse-support bound]
\label{lem:sparse-support}
Let $Q\in\mathcal B_m$, write $\norm{Q}_2^2=2s$, and put
$M=2^{m-1}$.  For $|\beta|\le\delta$,
\begin{equation}
\label{eq:sparse-support}
\frac{\cE_\beta(Q)}{\cC(\beta)}
\ge2s\bigl(1-H_\delta(\min\{s,M\})\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The coefficient sum is zero, so the positive and negative masses agree.
Each is at most $M$, by the expansion into $2^m$ signed subset terms,
and at most $s$, since $\norm{Q}_1\le\norm{Q}_2^2=2s$.
Each sign support therefore contains at most $p=\min\{s,M\}$ points.
The integer $s$ is well-defined because the squared norm is even.

At a fixed integer exponent there are at most two other exponents at
each positive distance.  Since $\rho_\delta(j)$ decreases, the sum of
any $p$ off-diagonal entries bounded by \cref{eq:rho-majorant} is at
most $H_\delta(p)$.  If $\beta>0$, the off-diagonal Fourier
coefficients are negative.  Discard the nonnegative interactions
between opposite signs and apply the row-sum bound to each same-sign
block.  If $\beta<0$, the off-diagonal Fourier coefficients are
positive.  Discard the nonnegative same-sign interactions.  The
remaining rectangular matrix has row sums and column sums at most
$H_\delta(p)$, and therefore has operator norm at most
$H_\delta(p)$.  Apply
$2\norm{u}_2\norm{v}_2\le\norm{u}_2^2+\norm{v}_2^2$ to the two
coefficient vectors.  At $\beta=0$ the assertion is immediate.
\end{proof}

Suppose $G\le2^m$ is an even lower bound for the squared norm on
$\mathcal B_m$, and $H_\delta(M)<1$.  Define the finite minimum
\begin{equation}
\label{eq:B-bound}
B_{m,G}(\delta)=
\min_{\substack{G/2\le s\le M\\s\in\Z}}
2s\bigl(1-H_\delta(s)\bigr).
\end{equation}
For $s\ge M$, the right side of \cref{eq:sparse-support} increases
linearly in $s$.  Thus \cref{eq:B-bound} is a uniform lower bound for
$\cE_\beta(Q)/\cC(\beta)$ over all $Q\in\mathcal B_m$ and
all $|\beta|\le\delta$.

For a height-one polynomial
$Q_* = \sum_{a\in A}z^a-\sum_{b\in B}z^b$ with disjoint sets $A,B$
satisfying $|A|=|B|=m$, put
\begin{equation}
\label{eq:U-bound}
U_\delta(A,B)=2\max\left\{
\sum_{a\in A,\,b\in B}\rho_\delta(|a-b|),\quad
\sum_{\{a,a'\}\subset A}\rho_\delta(|a-a'|)
+\sum_{\{b,b'\}\subset B}\rho_\delta(|b-b'|)
\right\}.
\end{equation}
The within-set sums are over unordered two-element subsets.
Keeping only the interactions that can increase the energy gives
\begin{equation}
\label{eq:witness-upper}
\frac{\cE_\beta(Q_*)}{\cC(\beta)}\le2m+U_\delta(A,B)
\qquad(|\beta|\le\delta).
\end{equation}

\begin{theorem}[Explicit product exclusion intervals]
\label{thm:product-intervals}
For $(m,\delta,\eta)$ equal to
\[
(7,1/40,1/50),\qquad(9,1/60,1/4),\qquad(10,1/35,1/10),
\]
let $P_m$ be the monic quotient of the corresponding pair in
\cref{eq:large-pte}.  For $|\lambda-m|\le\delta$ and
$k=\floor\lambda$,
\begin{equation}
\label{eq:quantitative-product-exclusion}
\inf_{\substack{s\ge0,\ L_1,\ldots,L_k\ge1}}
\cE_\lambda\left(z^s\prod_{i=1}^kD_{L_i-1}\right)
\ge\cE_\lambda(P_m)+\eta\cC(\lambda-m).
\end{equation}
In particular, this product family cannot attain or approach the full
infimum anywhere in the indicated closed intervals.
\end{theorem}

\begin{proof}
Use the squared-norm bounds in \cref{eq:pure-lower}.  At the indicated
rational values of $\delta$, every term in
\cref{eq:rho,eq:B-bound,eq:U-bound} is rational.  Direct evaluation gives
the strict bounds in \cref{tab:product-intervals}; each row also satisfies
$H_\delta(2^{m-1})<1$.

\begin{table}[htbp]
\centering
\caption{Rational bounds used in the product exclusion intervals.}
\label{tab:product-intervals}
\small
\begin{tabular}{@{}ccccl@{}}
\toprule
$m$&$G$&$\delta$&$B_{m,G}(\delta)>$&$2m+U_\delta(A_m,B_m)<$\\
\midrule
7&16&$1/40$&$14243/1000$&$14222/1000$\\
9&20&$1/60$&$18418/1000$&$18146/1000$\\
10&24&$1/35$&$20392/1000$&$20281/1000$\\
\bottomrule
\end{tabular}
\end{table}

The differences between the last two columns exceed $1/50$, $1/4$
and $1/10$, respectively.  The finite minima in \cref{eq:B-bound}
require $57$, $247$ and $501$ rational comparisons; the program
\path{anc/verify_pte.py} performs them using integers and
fractions.  Combining \cref{eq:sparse-support,eq:witness-upper}
gives the uniform gaps for pure $m$-factor products.  The transformation
in the proof of \cref{thm:gap-persistence} covers both sides of each
integer and yields \cref{eq:quantitative-product-exclusion}.
\end{proof}

\section{Finite-degree structure and exact computation}
\label{sec:computation}

\subsection{Rational energy functions and algebraic transitions}

Dividing the energy by $\cC(\lambda)$ makes every Fourier coefficient
rational in $\lambda$.  At a fixed degree, positive definiteness bounds
the coefficients of all possible minimizers locally uniformly in the
parameter.  These two facts reduce changes of minimizer to crossings
of finitely many rational functions.

Define
\begin{equation}
\label{eq:rational-fourier}
r_0(\lambda)=1,\qquad
r_j(\lambda)=\frac{c_j(\lambda)}{\cC(\lambda)}
=(-1)^j\prod_{h=0}^{j-1}\frac{\lambda-h}{\lambda+h+1}
\quad(j\ge1).
\end{equation}
For $P(z)=\sum_{i=0}^Na_iz^i$, write
\begin{equation}
\label{eq:rational-energy}
R_P(\lambda)=\frac{\cE_\lambda(P)}{\cC(\lambda)}
=\sum_{i=0}^Na_i^2+
2\sum_{j=1}^Nr_j(\lambda)\sum_{i=0}^{N-j}a_i a_{i+j}.
\end{equation}
This is a rational function with no pole on $(0,\infty)$.
Multiplication by a monomial leaves $R_P$ unchanged.  We regard two
polynomials as equivalent if removing their maximal monomial factors
gives the same polynomial.  Each such class with a representative of
degree at most $N$ has a unique representative of exact degree $N$.

\begin{theorem}[Local finiteness and algebraic transitions]
\label{thm:rational-phases}
Fix $N\ge0$ and a compact interval $K\subset(0,\infty)$.
There is a finite collection of monic integer polynomials of exact
degree $N$ such that
\begin{equation}
\label{eq:finite-envelope}
\frac{F_N(\lambda)}{2\pi\cC(\lambda)}
=\min_P R_P(\lambda)\qquad(\lambda\in K).
\end{equation}
Two energy functions in this collection are identical if and only if
the corresponding coefficient autocorrelations are identical.
After identical functions are merged, every crossing of two branches
is an algebraic number of degree at most $N$, and there are only
finitely many such crossings in $K$.  Between them, $F_N$ is real
analytic and the set of minimizing polynomials, modulo monomial
factors, is constant.
\end{theorem}

\begin{proof}
Let $T_N(\lambda)=(r_{|i-j|}(\lambda))_{0\le i,j\le N}$.
Its quadratic form at a nonzero real vector is the positive integral
in \cref{eq:energy-definition}, divided by $\cC(\lambda)$.
The weight is positive almost everywhere, so $T_N(\lambda)$ is positive
definite.  Continuity and compactness give a uniform lower bound
$\nu_K>0$ for its smallest eigenvalue.
The monomial $z^N$ has normalized energy one.  Thus every minimizing
integer vector satisfies
\[
\nu_K\sum_{i=0}^Na_i^2\le1.
\]
There are only finitely many such vectors with $a_N=1$.
This proves existence of the finite-degree minimum and
\cref{eq:finite-envelope}.

The common denominator
\[
\Delta_N(\lambda)=\prod_{h=1}^N(\lambda+h)
\]
is positive on $K$, and $\Delta_NR_P$ is an integer polynomial of
degree at most $N$.  Differences between distinct branches therefore
have at most $N$ zeros, each algebraic of degree at most $N$.
For $q$ distinct branches, their total number of crossings is at most
$N\binom q2$.  The endpoints of $K$ need not be algebraic.

Finally, $r_0,\ldots,r_N$ are linearly independent as rational functions.
For $N=0$ this is immediate.  For $N\ge1$, only $r_N$ has a pole at
$-N$, with nonzero residue.
Successively examining $-N,-N+1,\ldots,-1$ proves independence.
The formula in \cref{eq:rational-energy} gives the autocorrelation assertion.
On an interval without crossings, the ordering of all distinct
branches is constant, proving the final statements.
\end{proof}

\subsection{Exact enumeration of the full coefficient lattice}

For rational $\lambda>0$ and $N\ge1$, the normalized energy is a
positive definite rational quadratic form in the free integer
coefficients.  Completing the square and using a triangular
decomposition gives finite bounds at each stage of the enumeration.
Write $P=z^N+\sum_{i=0}^{N-1}a_i z^i$, and set
\[
T=(r_{|i-j|})_{0\le i,j<N},\qquad
v=(r_N,r_{N-1},\ldots,r_1)^{\mathsf T}.
\]
Then
\begin{equation}
\label{eq:quadratic-search}
R_P=a^{\mathsf T}Ta+2v^{\mathsf T}a+1
=\mu+(a-c)^{\mathsf T}T(a-c),
\end{equation}
where $c=-T^{-1}v$ and $\mu=1-v^{\mathsf T}T^{-1}v$.
Take the exact rational decomposition
$T=LDL^{\mathsf T}$, with $L$ unit lower triangular and $D$ positive
diagonal.  Assigning $a_{N-1},a_{N-2},\ldots,a_0$ in this order gives
\begin{equation}
\label{eq:triangular-search}
R_P=\mu+\sum_{i=0}^{N-1}D_{ii}
\left(a_i-c_i+\sum_{j>i}L_{ji}(a_j-c_j)\right)^2.
\end{equation}

\begin{proposition}[Completeness of the enumeration]
\label{prop:enumeration}
Start with any admissible polynomial and its exact rational energy
$B$.  At each step of \cref{eq:triangular-search}, enumerate all integers
whose contribution does not exceed the remaining bound, and replace
$B$ whenever a smaller value is reached.  If all branches are exhausted,
the final value equals $F_N(\lambda)/(2\pi\cC(\lambda))$.
Retaining equality branches also determines all minimizers modulo
monomial factors.
\end{proposition}

\begin{proof}
Every diagonal contribution is nonnegative.  A branch whose partial
sum exceeds the current bound cannot contain an improving point or a
tie.  Conversely, every vector with value at most the current bound
satisfies all partial inequalities and is visited.  Positive
definiteness makes the initial ellipsoid bounded, so it contains
finitely many integer vectors.  Bound updates only remove points whose
values exceed an already attained value.  Complete exhaustion therefore
leaves the minimum and all ties.  The monomial representation at exact
degree $N$ covers every polynomial of degree at most $N$.
\end{proof}

All branch endpoints are computed without rounding.  If a conditional
center is $p/q$ in lowest terms and the squared radius is $R\ge0$,
then admissible integers satisfy
\[
|qa_i-p|\le\operatorname{isqrt}\bigl(\floor{q^2R}\bigr),
\]
where $\operatorname{isqrt}$ denotes the integer square root.
The implementation clears denominators in
\cref{eq:triangular-search}, so each pruning decision uses only integer
arithmetic.  At every leaf it independently reevaluates
\cref{eq:rational-energy}.  The search imposes no symmetry or sign
restriction on the coefficients.

The program \path{anc/exact_toeplitz.py} uses the Python standard
library.  Its output records the rational objective, all minimizing
representatives, the recursive node count, the completion status and
a hash of the program.  A node limit yields only an admissible upper
bound.  The separate product enumeration visits all nondecreasing
tuples $L_1\le\cdots\le L_k$ with $\sum_i(L_i-1)\le N$ and evaluates
their sparse binomial products exactly.

\subsection{Finite-degree values}

\Cref{tab:degree34} gives the quarter-step grid through six at degree
bound $34$.  The first three intervals follow from the analytic
theorems, and the integer rows follow from the displayed ideal pairs.
All nine noninteger rows above three were obtained by complete
enumeration of the full integer lattice.  In those rows a product
representative attains the finite-degree minimum.  The listed lengths
mean $\prod_iD_{L_i-1}$; factors of length one are omitted.
The displayed decimals approximate exact values of the form
$r\cC(\lambda)$, with $r\in\Q$ recorded in the accompanying data.

\begin{table}[htbp]
\centering
\caption{Exact minima $F_{34}(\lambda)/(2\pi)$ on the quarter-step grid.}
\label{tab:degree34}
\small
\begin{tabular}{@{}crrll@{}}
\toprule
$\lambda$&$F_{34}(\lambda)/(2\pi)$&degree&lengths&basis\\
\midrule
$1/4$&1.0787052024&0&$\varnothing$&Interval theorem\\
$1/2$&1.2732395447&0&$\varnothing$&Interval theorem\\
$3/4$&1.5737874654&0&$\varnothing$&Interval theorem\\
$1$&2.0000000000&0&$\varnothing$&Integer theorem\\
$5/4$&2.1593372006&34&$(35)$&Interval theorem\\
$3/2$&2.5469988852&34&$(35)$&Interval theorem\\
$7/4$&3.1476575393&34&$(35)$&Interval theorem\\
$2$&4.0000000000&1&$(2)$&Integer theorem\\
$9/4$&3.9032487457&33&$(17,18)$&Interval theorem\\
$5/2$&4.2519542939&33&$(17,18)$&Interval theorem\\
$11/4$&4.9479850131&33&$(17,18)$&Interval theorem\\
$3$&6.0000000000&3&$(2,3)$&Integer theorem\\
$13/4$&5.6866081883&31&$(8,9,17)$&Enumeration\\
$7/2$&5.9830183496&31&$(8,9,17)$&Enumeration\\
$15/4$&6.7578167415&31&$(8,9,17)$&Enumeration\\
$4$&8.0000000000&7&$(2,3,5)$&Integer theorem\\
$17/4$&7.8857045648&34&$(5,6,11,16)$&Enumeration\\
$9/2$&8.2295955039&13&$(2,3,5,7)$&Enumeration\\
$19/4$&8.9152179618&13&$(2,3,5,7)$&Enumeration\\
$5$&10.0000000000&13&$(2,3,5,7)$&Integer theorem\\
$21/4$&10.5879471968&30&$(3,4,7,10,11)$&Enumeration\\
$11/2$&10.2373568706&30&$(3,4,7,10,11)$&Enumeration\\
$23/4$&10.7270972270&30&$(3,4,7,10,11)$&Enumeration\\
$6$&12.0000000000&16&$(2,3,4,5,7)$&Integer theorem\\
\bottomrule
\end{tabular}
\end{table}

The larger searches are summarized in \cref{tab:larger-searches}.
At $7/2$ and $N=80$, complete enumeration gives a unique minimizer
modulo monomial factors, represented by $D_{19}D_{20}D_{40}$ of degree
$79$, and
\begin{equation}
\label{eq:seven-halves-80}
\frac{F_{80}(7/2)}{2\pi\cC(7/2)}
=\frac{397421143002128}{2488650531906825}.
\end{equation}
At $9/2$ and $11/2$, the degree-$80$ runs stopped at $10^7$ nodes;
their values in the table are upper bounds.  The unrestricted values at these parameters follow independently from
\cref{thm:main-intervals}.

\begin{table}[htbp]
\centering
\caption{Larger exact lattice searches. Completed searches determine the
minimum; searches stopped at the node limit give upper bounds.}
\label{tab:larger-searches}
\small
\begin{tabular}{@{}ccrrl@{}}
\toprule
$\lambda$&$N$&energy $\cE_\lambda$&nodes&status\\
\midrule
$17/4$&61&7.7625934099&3\,894\,122&Complete\\
$3/2$&80&2.5465761241&1\,398&Complete\\
$5/2$&80&4.2455882227&149\,987&Complete\\
$7/2$&80&5.9487961058&2\,226\,136&Complete\\
$17/4$&80&7.7625934099&34\,239\,539&Complete\\
$9/2$&80&8.2295955039&10\,000\,000&Stopped: upper bound\\
$11/2$&80&9.9081780706&10\,000\,000&Stopped: upper bound\\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\subsection{A nonproduct interval at degree bounds 61 through 80}

Set
\begin{equation}
\label{eq:new-nonproduct}
\begin{split}
Q_*(z)&=1-z^9-z^{10}+z^{31}+z^{34}-z^{55}-z^{56}+z^{65},\\
P_*(z)&=Q_*(z)/(1-z)^4.
\end{split}
\end{equation}
Its positive and negative supports
$\{0,31,34,65\}$ and $\{9,10,55,56\}$ are symmetric about $65/2$.
The identity $65^2+3^2=47^2+45^2$ gives equal second centered moments;
symmetry gives the odd moments.  Thus $Q_*$ is divisible by $(1-z)^4$
and $P_*\in\cP$ has degree $61$.  The fourth power-sum difference is
$1\,108\,800$, so the order of vanishing is exactly four.

\begin{theorem}[A nonproduct interval from exact enumeration]
\label{thm:nonproduct-region}
For every $61\le N\le80$,
\begin{equation}
\label{eq:nonproduct-minimum}
\frac{F_N(17/4)}{2\pi\cC(17/4)}
=\frac{3278824635541247815125114181047484955184155424876416}
{40639891549624156371693126611609552341028229338209875}.
\end{equation}
All minimizing polynomials are $z^sP_*$ with $0\le s\le N-61$.
There is an $\varepsilon>0$ such that the same complete minimizer
classification holds for every $|\lambda-17/4|<\varepsilon$ and
every $61\le N\le80$.
None of these minimizers is a monomial times a product of
Dirichlet polynomials, whatever the number of factors.
\end{theorem}

\begin{proof}
Complete enumeration using \cref{prop:enumeration} at $N=61$ visits
$3\,894\,122$ nodes and returns $P_*$ as its sole representative.
At $N=80$ it visits $34\,239\,539$ nodes and returns the same sole
representative.  The rational value is \cref{eq:nonproduct-minimum};
the records for these runs include the full coefficient vector and
report no other minimizer modulo monomial factors.  The degree-$80$ computation also proves the assertion at
every intermediate degree, since $P_*$ is admissible from degree $61$
onwards.

For the open interval assertion, apply \cref{thm:rational-phases} on
a compact neighborhood of $17/4$.  Only finitely many coefficient
vectors can minimize.  At $17/4$ the exact-degree-$80$ representative
of $P_*$ has strictly smaller energy than every other vector in this
finite collection.  Continuity preserves these inequalities in a
sufficiently small neighborhood.  The argument again covers all
intermediate degree bounds.

Finally, $P_*$ has constant term one and coefficient four at $z$.
Thus a Dirichlet product representation would require exactly four
nonconstant factors, and $Q_*$ would be a product of four binomials.
Its lowest nonzero
coefficients would force the first two lengths to be $9,10$.
The zero coefficient at exponent $19$ forces the third length to be
$19$.  The total degree then forces the fourth length to be $27$.
That product has coefficient $-1$ at exponent $27$, contrary to $Q_*$.
The nonzero constant term also excludes a nontrivial monomial factor
in $Q_*$ itself.
\end{proof}

Numerically, $\cE_{17/4}(P_*)=7.7625934099\ldots$.
Enumeration of all $92\,582$ four-factor length tuples with degree
bound $80$ gives its minimum at $(11,12,23,34)$, with energy
$7.8094477516\ldots$.  The difference is $0.0468543417\ldots$; its exact value after division
by $\cC(17/4)$ is recorded in
\path{anc/results/nonproduct_17_4.json}.
The Pell limit in \cref{thm:pell-upper} gives the smaller
unrestricted value $F(17/4)/(2\pi)=7.3351953762\ldots$.
Exact rational comparison gives
$\cE_{17/4}(P_*)/\cC(1/4)>34/5$.  Thus the finite-degree minimum in
\cref{thm:nonproduct-region} lies strictly above the unrestricted
infimum.

\section{Compactness and regularity beyond fixed degree}
\label{sec:regularity}

Write $G(\lambda)=F(\lambda)/(2\pi\cC(\lambda))$.  We represent $G$ locally as a minimum by bounding the coefficient mass of a
suitable difference of $P$.  The distances between nonzero coefficients
may still tend to infinity.

\subsection{A compact family of rational functions}

\begin{lemma}[Uniform mass bound]
\label{lem:uniform-mass}
Fix $\lambda_0>0$ and choose the integer $m\ge0$ such that
$-1/2<\lambda_0-m\le1/2$.  Given $B>0$, there are a compact interval
$I\subset(m-1/2,m+1)\cap(0,\infty)$ with $\lambda_0$ in its interior
and a constant $L$ such that
\[
 \lambda\in I,\quad P\in\cP,\quad \cE_\lambda(P)\le B
 \quad\Longrightarrow\quad \norm{(1-z)^mP}_1\le L,
\]
where $\norm{\cdot}_1$ denotes the sum of the absolute coefficients.
\end{lemma}

\begin{proof}
Put $Q=(1-z)^mP$ and $\beta=\lambda-m$, so
$\cE_\lambda(P)=\cE_\beta(Q)$.  For $-1/2<\beta\le0$,
\[
 \cE_\beta(Q)\ge 4^\beta\norm{Q}_2^2\ge\tfrac12\norm{Q}_1
\]
by integrality.  This suffices if $\lambda_0<m$.
Otherwise put $\beta_0=\lambda_0-m\in[0,1/2]$.  For $0<\beta<1$,
let $s$ be the larger of the positive and negative masses of $Q$.
The interaction between the two signed parts is nonnegative, so
\cref{lem:mass-gap} gives
$\cE_\beta(Q)\ge S_s(\beta)=\cE_\beta(D_{s-1})$.

We have $S_n(\beta_0)\to\infty$.  At $\beta_0=0$ this follows from
$S_n(0)=n$.  For $0<\beta_0\le1/2$, \cref{lem:difference} gives
\[
 S_n(\beta_0)=2\sum_{h\ge1}\min(h,n)d_h(\beta_0),
 \qquad d_h(\beta_0)\asymp_{\beta_0} h^{-1-2\beta_0}
\]
by the gamma ratio in \cref{lem:fourier}.  Choose $n$ with
$S_n(\beta_0)>B$.  Continuity for this fixed $n$ gives
$S_n(\lambda-m)>B$ throughout a sufficiently small $I$.  For
$\beta>0$, monotonicity in \cref{eq:S-increments} now forces $s<n$,
so $\norm{Q}_1<2n$.  This argument also covers $\beta_0=1/2$,
where the divergence is logarithmic.
\end{proof}

Take $B>\cE_{\lambda_0}(1)$ in \cref{lem:uniform-mass} and shrink $I$
so that $\cE_\lambda(1)<B$ throughout $I$.  We can restrict the
infimum on $I$ to those $P$ with $\norm{Q}_1\le L$.  After removing
monomial factors, record each $Q$ by its ordered list of nonzero
coefficients and the successive gaps between their exponents.  There
are finitely many coefficient lists.  For each list take the closure
of the admissible gap vectors in the corresponding finite power of
\[
 \{1,2,\ldots\}\cup\{\infty\},
\]
where the finite points are isolated and a neighborhood of $\infty$
contains all sufficiently large integers.  The disjoint union $X$ of
these closures is countable and compact.

Each $x\in X$ defines a list of nonzero polynomials
$Q_1,\ldots,Q_b$ by splitting at the infinite gaps and starting each
remaining cluster at exponent zero.  Thus only lists arising as limits
of admissible polynomials occur.  Define
\begin{equation}
\label{eq:cluster-branch}
 R_x(\lambda)=\frac{1}{\cC(\lambda)}
 \sum_{a=1}^b\cE_{\lambda-m}(Q_a).
\end{equation}

\begin{proposition}[Compact minimum representation]
\label{prop:compact-envelope}
For $\lambda\in I$,
\[
 G(\lambda)=\min_{x\in X}R_x(\lambda).
\]
Each $R_x$ belongs to $\Q(\lambda)$ and has no pole on $I$.
For every $j\ge0$, the derivative $R_x^{(j)}(\lambda)$ is jointly
continuous in $(x,\lambda)\in X\times I$.
\end{proposition}

\begin{proof}
By \cref{eq:rational-fourier,eq:rational-energy} and the identity
\[
 \frac{\cC(\beta)}{\cC(\beta+m)}
 =\prod_{h=1}^{m}\frac{\beta+h}{2(2\beta+2h-1)},
\]
each branch is rational.  In the Fourier integral for
$c_n^{(j)}(\beta)$ the weight is
$|1-e^{i\theta}|^{2\beta}(\log |1-e^{i\theta}|^2)^j$.
These weights depend continuously on $\beta\in I-m$ in $L^1$ by
dominated convergence, since $\min I-m>-1/2$.  Their Fourier
coefficients tend to zero uniformly as $|n|\to\infty$ by the
Riemann--Lebesgue lemma applied to a finite $L^1$ approximation of
this compact family.  Thus all cross terms and their derivatives
vanish as the corresponding gaps tend to infinity.  This proves
joint continuity.  The points with only finite gaps are dense in
$X$ and give exactly the retained polynomial energies after
normalization.  Taking the minimum on the closure proves the formula.
\end{proof}

\subsection{Regularity and attainment}

\begin{theorem}[Regularity of the unrestricted minimum]
\label{thm:regularity}
Both $F$ and $G$ are locally Lipschitz and locally semiconcave on
$(0,\infty)$.  Moreover, $F_N\to F$ uniformly on compact intervals.
Writing $X_\lambda=\{x\in X:R_x(\lambda)=G(\lambda)\}$ in the
representation above, we have at every interior point of $I$
\begin{equation}
\label{eq:envelope-slopes}
 G'_+(\lambda)=\min_{x\in X_\lambda}R'_x(\lambda),
 \qquad
 G'_-(\lambda)=\max_{x\in X_\lambda}R'_x(\lambda).
\end{equation}
Every point of nondifferentiability of $F$ is algebraic.
The function $G$ is locally rational over $\Q$ on a dense open
subset of $(0,\infty)$, and $G(\lambda)\in\Q(\lambda)$ at every
$\lambda>0$.
\end{theorem}

\begin{proof}
On $I$ the branches $R_x$ and $2\pi\cC R_x$ have uniformly bounded
first and second derivatives by \cref{prop:compact-envelope}.  Their
minima inherit the common Lipschitz bound.  Subtracting
$K\lambda^2/2$, with $K$ an upper bound for all second derivatives,
makes each branch concave and hence also its minimum concave.  This
is local semiconcavity.  The continuous functions $F_N$ decrease to
the continuous function $F$, so Dini's theorem gives uniform
convergence on compact intervals.

For $h>0$, any $x\in X_\lambda$ gives
$G(\lambda+h)-G(\lambda)\le R_x(\lambda+h)-R_x(\lambda)$.
The reverse inequality holds with $x$ replaced by any
$x_h\in X_{\lambda+h}$.  Every limit point of $x_h$ as $h\downarrow0$
belongs to $X_\lambda$.  Dividing by $h$ and using joint continuity
of the derivatives gives the first formula in
\cref{eq:envelope-slopes}.  The left derivative follows in the same way.
Unequal slopes require two distinct rational functions over $\Q$
to coincide at $\lambda$, which forces $\lambda$ to be algebraic.
Multiplication by $2\pi\cC$ preserves differentiability in both
directions.

Finally the closed sets $\{\lambda\in I:G(\lambda)=R_x(\lambda)\}$
form a countable cover of $I$.  By the Baire category theorem the
union of their interiors is dense in $I$.  As $\lambda_0$ was
arbitrary, this gives the stated open set.  The pointwise assertion
follows directly from the minimum representation.
\end{proof}

\begin{corollary}[Slopes at the integers]
\label{cor:integer-slopes}
For each integer $m\ge1$ there is a neighborhood of $m$ on which
the infimum defining $F$ can be restricted to the polynomials
$P\in\cP$ satisfying $\norm{(1-z)^mP}_2^2=\cM_m$.
For $Q=(1-z)^mP=\sum_i q_i z^i$ put
\[
 H(Q)=\sum_{i<j}\frac{q_iq_j}{j-i}.
\]
Over this restricted class,
\[
 \frac{F'_+(m)}{2\pi}=-2\sup_Q H(Q),\qquad
 \frac{F'_-(m)}{2\pi}=-2\inf_Q H(Q).
\]
Both numbers are rational.
\end{corollary}

\begin{proof}
At $\lambda=m$ the unnormalized branches
$\cC(\lambda)R_x(\lambda)$ have integer values equal to the sum
of squares of the recorded coefficients.  Their common Lipschitz
bound preserves the gap between the minimum and all larger values
on a sufficiently small neighborhood.  All norm minimizers are
included since their energies at $m$ are at most $\cE_m(1)<B$.
The coefficient list is locally constant on $X$, so the minimizing
lists at $m$ still have a dense subset of finite gap vectors.
By \cref{eq:rational-fourier}, $c_0'(0)=0$ and $c_j'(0)=-1/j$
for $j\ge1$.  The derivative of each unnormalized branch at $m$
is therefore $-2\sum_a H(Q_a)$.  Applying the argument of
\cref{eq:envelope-slopes} to these branches proves the formulas.
Both extreme slopes are attained on $X_m$ and are rational sums.
\end{proof}

\begin{proposition}[Persistence of attainment]
\label{prop:attainment-persistence}
If $F(\lambda_0)$ is attained at a transcendental $\lambda_0>0$,
then, modulo monomial factors, the minimizing polynomials form a
finite set that remains unchanged throughout a neighborhood of
$\lambda_0$.
\end{proposition}

\begin{proof}
Let $P$ be a minimizer and set $Q=(1-z)^mP$ as above.  For every
$x\in X_{\lambda_0}$, equality of $R_x$ and $R_P$ at a transcendental
point implies their identity as rational functions.  Cancelling
$\cC(\beta)/\cC(\lambda)$ and using the linear independence of the
$r_j(\beta)$ proved in \cref{thm:rational-phases} gives equality of
the autocorrelations, or equivalently
\[
 |Q(e^{i\theta})|^2=\sum_{a=1}^b|Q_a(e^{i\theta})|^2.
\]
As $\theta\to0$, the left side is $O(|\theta|^{2m})$.  Nonnegativity
forces every $Q_a$ to be divisible by $(1-z)^m$.  The last cluster
has leading coefficient $(-1)^m$, so $Q_b/(1-z)^m$ belongs to $\cP$.
If $b>1$, this polynomial would have strictly smaller energy at
$\lambda_0$ than $P$ by \cref{eq:cluster-branch}.

Thus every point of $X_{\lambda_0}$ has only finite gaps and is
isolated in $X$.  Since $X_{\lambda_0}$ is compact it is finite.
Its complement in $X$ is compact as well and, if nonempty, has a
strict energy gap at $\lambda_0$ that persists locally.  All branches
in $X_{\lambda_0}$ are identical, which proves the assertion.
\end{proof}

\subsection{The range of the normalized error}

\begin{corollary}
\label{cor:range}
For each $k\ge7$, $A_k$ is a strictly decreasing homeomorphism
of $(0,1)$ onto the open interval with endpoints
\[
 \frac{\cM_{k+1}}2-k-1
 \quad\text{and}\quad
 \begin{cases}
  2(k-1-\sup_Q H(Q)), & \cM_k=2k,\\
  +\infty, & \cM_k>2k.
 \end{cases}
\]
The supremum is over the norm minimizers at $k$ in
\cref{cor:integer-slopes}. Finite endpoints are rational. Moreover
$A_k(\alpha)$ is algebraic if and only if $\alpha$ is algebraic.
\end{corollary}

\begin{proof}
Continuity and strict monotonicity follow from
\cref{thm:regularity,thm:monotonicity}. At one the denominator in
\cref{eq:defect} tends to two and $B_k(1)=2(k+1)$ by continuity.
At zero the denominator is asymptotic to $\alpha$, while
$B_k(0)=2k$ and $B_k'(0)=-2(k-1)$. The endpoint formulas now follow
from \cref{cor:integer-slopes}. By \cref{prop:compact-envelope}, every
value $A_k(\alpha)$ is realized by a locally majorizing rational
function over $\Q$, since the gamma factors for parameters differing
by $k$ have rational quotient. No such function can be constant,
as $A_k$ is strictly larger immediately to the left of $\alpha$.
A nonconstant rational function over $\Q$ takes an algebraic value
at a point of its domain exactly when that point is algebraic.
\end{proof}

\section{Further questions}
\label{sec:questions}

\begin{question}
Which ideal pairs of size seven determine $F(6+\alpha)$ for
$\alpha_c\le\alpha<1$? Is the infimum attained throughout this range?
\end{question}

The transition in \cref{thm:transition} is the unique solution of
$J_6(\alpha)=1$. The bound $\alpha_c<0.785784$ comes from one finite
competitor. Isolating the exact root requires a comparison with
all admissible limiting configurations. By
\cref{prop:attainment-persistence}, any transcendental parameter
at which a finite minimizer exists belongs to an open interval with
a fixed finite list of minimizers up to monomial factors.

\begin{question}
For $k\ge7$, which configurations give the strictly decreasing
normalized error $A_k$? Is the lower envelope locally a minimum
of finitely many rational functions after normalization?
\end{question}

The obstruction in \cref{thm:obstruction} excludes all families with
$2k$ unit coefficients, diverging diameters and bounded pair widths.
It leaves open the possibility that some widths and some gaps diverge
on different scales. The compact representation in
\cref{prop:compact-envelope} retains such limits, but does not classify
the admissible gap vectors.

\begin{question}
Does a multiplicity-free ideal PTE pair of size eleven exist?
Equivalently, is $F(11)=44\pi$ or $48\pi$?
\end{question}

By \cref{cor:higher-crossing}, the first alternative holds exactly
when $F(10+\alpha)$ crosses $2\pi L_{10}(\alpha)$ for some
$0<\alpha<1$. More generally, the sequence $\cM_m$ is even,
nondecreasing and submultiplicative, with
$2m\le\cM_m\le m(m-1)+2$. Determining its growth would sharpen the
interpolation bounds for real parameters.

\subsection*{Computational material}

The accompanying \path{anc} directory contains the complete
programs and exact data used in this paper.  Its \path{README.yaml}
specifies the normalization, commands and completion states.
The PTE and product-exclusion identities are checked by
\path{verify_pte.py}. The order-four Pell identities are checked
by \path{verify_pell.py}. The order-five and order-six examples,
partial-sum tests and the rational comparisons bounding $\alpha_c$ are
checked by \path{verify_intervals.py}. The full coefficient-lattice and restricted-product enumerations use
\path{exact_toeplitz.py} and \path{exact_products.py}.
The table records are checked by \path{verify_results.py}.  The critical-point decimals
are calculated separately by \path{critical_point.py}.  The existence
and uniqueness of that critical point follow from \cref{prop:shape}
independently of its numerical approximation.

\end{document}